%% file: main.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Undecidability of uniform exponential stability under continuous-time switching between two matrices},
  pdfauthor={Haibo Lu},
  pdfsubject={Arbitrary switching, effective closed sets and dissipative linear systems},
  pdfkeywords={maximal Lyapunov exponent, undecidability, switched systems, Metzler matrices}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{construction}[theorem]{Construction}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}
\newcommand{\cS}{\mathcal S}
\newcommand{\op}[1]{\operatorname{#1}}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\step}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\parthead}[1]{\par\noindent\textbf{(#1)}\enspace}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\ad}{ad}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\One}{\mathbf{1}}
\begin{document}
\title[Uniform exponential stability under switching]{Undecidability of uniform exponential stability under continuous-time switching between two matrices}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{29 December 2026}
\begin{abstract}
We prove that uniform exponential stability of a continuous-time linear
system is undecidable under arbitrary measurable switching between
two rational matrices of fixed order. Only one off-diagonal entry need
vary. The maximal Lyapunov
exponent is computable, and strict negativity is complete for the
computably enumerable sets. For rational affine families of finite lists on a parameter cube,
the sets where the exponent vanishes are exactly the effectively
closed sets.
We realize each such set by pairs with nonpositive exponent and
exponential decay under every periodic law in the convex hull.
For one pair we exhibit a common nonincreasing quadratic norm at each
parameter. A second pair is strictly Metzler with parameter changes
of rank at most one. For finite lists sharing one nonincreasing norm
throughout the cube, such changes give exactly unions of faces as zero
sets. Skew changes of rank at most two suffice for all effectively
closed sets.
\end{abstract}
\maketitle
\input{sections/introduction}
\input{sections/growth}
\input{sections/rank}
\input{sections/relation}
\input{sections/finite}
\input{sections/pulses}
\input{sections/motions}
\input{sections/tensors}
\input{sections/pairs}
\input{sections/lie}
\input{sections/metzler}
\input{sections/conclusions}

\input{sections/references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}
Given finitely many rational matrices, can one decide whether all
solutions of the associated switched differential equation decay at
a uniform exponential rate? One can establish uniform decay by finding
a time at which every transition contracts by a common factor.
A period map of spectral radius greater than one certifies positive
maximal growth. These two tests leave a third possibility. Every periodic law may
give exponential decay while the maximal growth rate is zero
\cite[Theorem~3]{Morris}. We prove that distinguishing this case
from uniform exponential decay is undecidable even for a pair.

Let $\cA=(A_1,\ldots,A_m)$ be a nonempty list of real $n\times n$
matrices. We consider
\begin{equation}\label{eq:model}
 \dot x(t)=A_{\sigma(t)}x(t),\qquad
 \sigma\colon[0,\infty)\longrightarrow\{1,\ldots,m\}\quad\text{measurable}.
\end{equation}
Write $\Phi_\sigma(t,s)$ for the transition from $s$ to $t$,
and $\Phi_\sigma(t)=\Phi_\sigma(t,0)$. Uniform exponential stability
(UES) means that there exist $C,\eta>0$ such that
$\norm{\Phi_\sigma(t)}\le C\ee^{-\eta t}$ for all $\sigma$ and
all $t\ge0$. Equivalently the maximal Lyapunov exponent
\begin{equation}\label{eq:lambda}
 \lambda(\cA)=\lim_{T\to\infty} T^{-1}\log M_{\cA}(T),
 \qquad M_{\cA}(T)=\sup_\sigma\norm{\Phi_\sigma(T)},
\end{equation}
is strictly negative. We also consider measurable matrix functions on
$[0,\infty)$ taking values in $\conv\{A_1,\ldots,A_m\}$.
We call these \emph{hull laws}. A \emph{listed law} takes values in
the list itself. Equation~\eqref{eq:model} allows arbitrary holding
times and arbitrary measurable switching. No resets, sampling schedule or state constraints are imposed.

We call a set of finite inputs computably enumerable (c.e.) if an algorithm
halts exactly on its members. We use computable many-one reductions,
so completeness means membership in the class and that every problem in
the class reduces to the stated one. We write co-c.e.\ for the
complements of c.e.\ sets. Inputs use ordinary binary descriptions of rational numbers.
Uniform computability of a real quantity means that one algorithm gives
a rational approximation with error at most $2^{-k}$ from the input
and any requested $k\in\N$.

\begin{mainthm}\label{thm:decision}
For finite lists of rational matrices the exponent $\lambda$ is a
uniformly computable real. UES is c.e.-complete. Each of $\lambda=0$
and $\lambda\ge0$ is co-c.e.-complete.

These three completeness assertions hold on a single fixed affine
line of pairs $(G_0,G_1(s))$ of fixed order, with only a dyadic
$s\in(0,1)$ as input. The only changing entry is one off-diagonal
entry of $G_1(s)$, equal to $-(1+s)/2$. For each $s\in[0,1]$ the
pair admits a common nonincreasing quadratic norm, and each
periodic hull law gives exponential decay. At every parameter
where UES fails, some locally piecewise constant listed law has a
trajectory bounded away from zero.
\end{mainthm}

Thus two is the least number of matrices for undecidability. For one
matrix, Jordan form gives UES exactly when the characteristic polynomial
has no root $u+\ii v$ with $u\ge0$. The real and imaginary parts
give a decidable polynomial test in $u,v$ as recalled in
Section~\ref{sec:cert}. For any number of matrices a decision
procedure promised a nonzero exponent can compute successive
enclosures until one excludes zero. The assertion about periodic laws
allows the decay constants to depend on the law.

\subsection{Stability regions and rank}\label{sec:regions}
To describe exactly how the zero exponent can occur, let $I=[0,1]$.
For $p\ge1$ fix an effective binary coding of Turing machines with
decidable syntax. Index the finite programs from zero in order of
length and then lexicographically. Each starts on a blank tape. Of its delimited
output records we keep those coding open boxes in $\R^p$ with
rational endpoints. Delays, repetitions and silence are allowed.
A set is \emph{effectively open} in $I^p$ if it is the intersection
of $I^p$ with the union of the boxes printed by some program.
Its complement $K$ in $I^p$ is \emph{effectively closed}.
We specify $K$ by the finite index of such a program.

In a rational affine family, every matrix entry is affine
in $s\in I^p$ with rational coefficients. Write $\lambda(s)$ for the
exponent of the list at fixed $s$. A strictly Metzler matrix has
strictly positive entries off the diagonal.

\begin{mainthm}\label{thm:regions}
For each $p\ge1$, the sets $\{s\in I^p:\lambda(s)=0\}$ of rational
affine families of finite lists are exactly the effectively closed
sets. The UES regions are exactly the effectively open sets.

Given $p$ and the index of a program enumerating $I^p\setminus K$,
one can effectively construct a rational affine pair $(G_0,G_1(s))$
with $G_0$ fixed, of order depending only on $p$, such that
\begin{equation}\label{eq:target}
 \lambda(s)\le0,\qquad \lambda(s)=0\ \Longleftrightarrow\ s\in K.
\end{equation}
Transitions are uniformly bounded over the cube. There is a $\delta>0$ such that every eigenvalue of every
matrix in every fixed-parameter hull has real part at most $-\delta$. For each fixed parameter,
every periodic hull law gives exponential decay. There are three
choices of realization.
\begin{enumerate}
\item\label{it:entry} Exactly $p$ entries vary, all in one column.
At each $s$ a positive definite diagonal matrix $Q(s)$
defines a common nonincreasing norm $(x\tp Q(s)x)^{1/2}$ for the pair.
\item\label{it:fixed} Both matrices have symmetric part $-\Pi$ for
one fixed orthogonal projection $\Pi$. The difference $G_1(s)-G_1(s')$
is skew-symmetric of rank at most two.
\item\label{it:positive} Both matrices are strictly Metzler.
The difference $G_1(s)-G_1(s')$ has rank at most one.
\end{enumerate}
In \textup{(\ref{it:entry})} and \textup{(\ref{it:fixed})} the matrices generate
$\gl_n(\R)$ as a real Lie algebra at every parameter. In the indicated
quadratic norm, Euclidean in \textup{(\ref{it:fixed})}, each countably valued hull
law contracts strictly over every interval of positive length.
In each version a single pair on the cube suffices, followed by
restriction to a slab and rational affine rescaling of the first
parameter.
\end{mainthm}

Strict contraction on every interval is compatible with a trajectory
bounded away from zero. For instance, at $s\in K$ in
Theorem~\ref{thm:regions}(1), every listed law contracts strictly.
Yet $M_{\cA}(T)=1$ in the indicated quadratic norm for every $T>0$. We concatenate listed laws with summable errors
along a constant-norm hull trajectory to obtain the witness in
Theorem~\ref{thm:decision}.

Parameters are held fixed along each trajectory unless switching
between parameters is explicitly allowed. The reduction in
Theorem~\ref{thm:decision} also works on a fixed line of strictly
Metzler pairs, with the rank restriction of
Theorem~\ref{thm:regions}(\ref{it:positive}). A zero set in \eqref{eq:target} can
have interior. Other examples have positive measure and contain no
computable point. The different rank bounds in
Theorem~\ref{thm:regions}(1) and (2) reflect an obstruction that
applies to arbitrary norms.

\begin{mainthm}\label{thm:rank}
Let $P$ be a nonempty compact polytope and let the list of real
matrices $(A_1(s),\ldots,A_m(s))$ depend affinely on $s\in P$.
Suppose that
$\rank(A_j(s)-A_j(s'))\le1$ for all $j,s,s'$.
Let $\Lambda$ be the exponent of the union of the lists over the
vertices of $P$. Write $\lambda(s)$ for the exponent at fixed $s$. If
$\lambda(s)=\Lambda$ at any relative interior point, then $\lambda=\Lambda$ on $P$. In particular, if
$\Lambda\le0$, the zero set is a union of closed faces of $P$.
Conversely every such union occurs for a finite list with a common
nonincreasing norm over $P$, with rational affine entries when $P$
is rational.
\end{mainthm}

A single nonincreasing norm on the entire family implies
$\Lambda\le0$. Hence the rank bound in Theorem~\ref{thm:regions}(2)
is sharp under this hypothesis. Even without a common norm, an affine
description with fewer than $p$ varying scalar entries has a nonzero
direction of constancy. It cannot have just one interior point as zero
set. These rank and sparsity statements concern changes with the
parameter. They impose no rank bound on $G_1(s)-G_0$. A different
problem arises when the modes themselves have rank-one differences,
as in the Metzler lists $A+bc_i\tp$ of Fornasini and Valcher
\cite[Eq.~(2)]{FV}.

\subsection{Relation to earlier results}
Gurvits and Olshevsky \cite[Theorem~1 and \S III, Lemma~5]{GO}
proved NP-hardness of testing UES even with nonpositive symmetric
parts. Their block matrices have a dissipative subspace coupled to
an undamped subspace. For two Hurwitz matrices with a common weak
quadratic Lyapunov function, Balde, Jouan and Naciri
\cite[Theorem~2]{BJN} characterized uniform asymptotic stability by
observability for every measurable convexified input on the common
kernel of the dissipation. We use a special case with identical
dissipation in all modes and construct the undamped dynamics and
the observation map together.

For every fixed number of modes $m\ge3$, the preprint of
Shevchenko, J.~Liu and X.~Liu \cite[Corollary~4.1]{SLL} proves
undecidability of uniform boundedness of transitions at each fixed
order $n\ge94$ and of $\lambda\le0$ with variable order.
Both results hold even for Metzler matrices. Lemma~\ref{lem:closure}
gives the same finite-time suprema for their piecewise constant laws
and our measurable laws.

Their construction associates to each discrete matrix $M_i$ a
generator $T_i(x,y)=(-x,M_i x)$. Since $\ee^{tT_i}(0,y)=(0,y)$ for
every $y$ and $t\ge0$, we have $\lambda\ge0$ on the entire image. Thus
$\lambda\le0$ there means $\lambda=0$, equivalently that the
discrete joint spectral radius is at most one
\cite[Definition~3.1 and Theorem~3.3]{SLL}. Their reduction already
implies undecidability of $\lambda=0$ at variable order.

None of these systems has UES. The authors leave decidability of
uniform asymptotic stability open \cite[Remark~4.2 and \S5]{SLL}.
Replacing each generator $A$ by $A-\varepsilon\Id$ changes
$\lambda$ to $\lambda-\varepsilon$. Shevchenko, J.~Liu and X.~Liu
\cite[\S5]{SLL} show that no algorithm can choose a rational
$\varepsilon>0$ on every input with $\varepsilon\le\lambda$ whenever
$\lambda>0$. This also follows from computability of $\lambda$, since
an approximation within $\varepsilon/3$ would then decide equality to zero.
On the fixed line of Theorem~\ref{thm:decision} all transitions are
bounded and the alternatives are $\lambda<0$ and $\lambda=0$.

Protasov and Jungers \cite[Problem~1 and Theorems~3--4]{PJ}
studied discretization with an error tolerance, with explicit estimates
under a real spectrum hypothesis. A positive minimum dwell time permits
other discretizations \cite[Theorem~5]{MP}. In \eqref{eq:model} the
quantifier ranges over all signals. Choosing a single stabilizing law
\cite[Theorems~A and~C]{LuO} and testing stability for all sufficiently
small singular perturbations \cite[Appendix~A.7]{LuI}
give different decision problems.

Periodic stability for hull laws is especially relevant at zero.
Morris \cite[Theorem~3 and pp.~11--12]{Morris} gave a counterexample
with four modes in dimension four and asked about fewer modes and about
Metzler matrices. Bochi and Morris \cite[Theorem~3.9]{BM} proved that
periodic asymptotic stability implies UES in real dimensions at most
three. Taking $K=I$ in Theorem~\ref{thm:regions}(3) gives a rational
counterexample with two strictly Metzler matrices. Our construction
uses large dimension.

For discrete products, Blondel and Tsitsiklis
\cite[Theorem~2]{BT} proved undecidability of boundedness and of the
non-strict joint spectral radius test at one. Several recent
preprints treat the strict test. Chen
\cite[Theorem~1, Corollary~15 and p.~15]{Chen} encodes halting by
joint spectral radius below one versus equality to one for nonnegative
rational lists of variable length and order. This gives
c.e.-completeness and precludes a total computable bound on the
least length at which all products have maximum absolute row sum
below one on stable inputs.
The reduction in \cite[Theorem~1.2 and Remark~1.5]{Hex} gives
bounded products with a fixed number of generators and variable
order.

Li \cite[Theorem~1 and pp.~14--16]{Li} gives a fixed affine pair
of nonnegative matrices with a c.e.-complete strict test on positive
dyadics up to $1/2$. Liu \cite[Theorem~1.2 and p.~4]{Liu} obtains
a c.e.-complete test on dyadics in $(0,1]$ for a fixed affine
pair of strictly positive matrices at each sufficiently large order.
Both constructions have uniformly bounded products
and every nonempty word is Schur stable. Li's symbolic outputs
range over all effectively closed sets of sequences on a finite
alphabet \cite[Lemma~7]{Li}. The real parameters of joint spectral
radius one in \cite[Theorem~1]{Li} form
$\{0\}\cup\{2^{-4^n}:n\in S\}$ for a prescribed co-c.e.\
$S\subseteq\N\setminus\{0\}$. Theorem~\ref{thm:regions} realizes
arbitrary effectively closed subsets of a real cube.
In continuous time the durations in $\exp(t A_j)$ are free.
Controlling products at selected durations alone would leave other
trajectories uncontrolled. We reduce directly from computation.

\subsection{Idea of the proof}
From the index of a program printing open boxes we construct a
compact directed relation with an infinite path exactly when the
parameter belongs to none of the printed boxes. The estimate for UES must hold for every
initial state. When the parameter belongs to an enumerated box, we must
therefore exclude even paths starting in the middle of a computation
on arbitrary real data.
Recursive tests of shorter computations, with a matching reverse pass,
allow us to prove this exclusion.

When the norm is nonincreasing, failure of UES is equivalent
to the existence of a nonzero hull trajectory of constant norm. In a first realization, several independent controls
read and transfer the coordinates of successive edges. For two matrices
there is only one scalar hull input. We represent an edge on a half-turn
of a rotation by a trigonometric polynomial. Its derivatives at the
endpoints record the two vertices. Along such an arc the square of the
input agrees almost everywhere with a rational function of $\ee^{\ii t}$.
Two Laurent coefficients at infinity determine the phase up to a
half-turn. For a fixed input we prove uniqueness up to scaling and
this phase ambiguity even over the complex numbers. We also exclude
infinitesimal variations other than scaling. These two facts let us impose the
polynomial equations by finitely many linear output rows on a tensor
power. Finally an asymmetric coupling fixes the parameter through
one column of one matrix.

\step{Organization}
Section~\ref{sec:growth} treats approximation and nondecay, and
Section~\ref{sec:rank} proves Theorem~\ref{thm:rank}.
Sections~\ref{sec:relation} and~\ref{sec:finite} give a proof of
undecidability for finite lists independent of the reduction to two
matrices. Sections~\ref{sec:pulses}--\ref{sec:tensors} construct the
scalar-input realization. Sections~\ref{sec:pairs}--\ref{sec:metzler}
give the pairs and complete the proofs of
Theorems~\ref{thm:decision} and~\ref{thm:regions}.
Section~\ref{sec:end} discusses consequences and limits.

\step{Conventions and notation}
The symmetric part is $(G+G\tp)/2$. Vectors are columns unless called
rows. Operator norms are induced, with Euclidean norm the default.
Transposes are bilinear also over $\C$. Time intervals have positive
length, laws are identified almost everywhere, and solutions are
locally absolutely continuous. Periods need not be minimal. Locally
piecewise constant laws have only finitely many pieces on each bounded
interval. We write $\N=\{0,1,\ldots\}$, $\Id$ for an identity matrix and
$\One$ for a vector of ones. A family is uniformly Hurwitz when
the spectral abscissae have a common strictly negative upper bound.

%% file: sections/growth.tex
\section{What finite transitions determine}\label{sec:growth}
We first prove the computability assertion and the necessary conditions
on parameter sets. We then identify the exact obstruction to UES for a
system with a nonincreasing norm. This step relates the auxiliary convex
controls in the construction to the listed laws in \eqref{eq:model}.

\subsection{Closure on a finite time interval}
Let $\cA$ be real and choose $B\ge1$ with $\norm{A_i}\le B$ for every
$i$. For a hull law $A(t)$ the integral equation
\[
 \Phi(t)=\Id+\int_0^t A(u)\Phi(u)\,du
\]
has a unique solution. Indeed the ordered integrals of degree $j$ in
the successive substitutions are bounded by $(Bt)^j/j!$, also giving
uniqueness by iteration on differences. The inverse solves
$\dot\Psi=-\Psi A$ with initial value $\Id$. Hence both norms are at
most $\ee^{Bt}$. Concatenation gives submultiplicativity of
$M=M_{\cA}$, and the bounds on the transition and its inverse give $\ee^{-Bt}\le M(t)\le\ee^{Bt}$. Dividing a long
interval into blocks of length $T>0$ and a remainder gives
\begin{equation}\label{eq:inf}
 \lambda=\inf_{T>0}\frac{\log M(T)}T
         =\inf_{N\in\N,\ N\ge1}\frac{\log M(N)}N .
\end{equation}
In particular the limit in \eqref{eq:lambda} exists. It is independent of the norm by norm
equivalence. A single $M(T)<1$ gives UES by the same decomposition,
and UES gives $M(N)<1$ for all large integers.

We will need compactness of paths as well as approximation of their
endpoints. We use measurable simplex coefficients for a hull law.
Such coefficients exist even for a redundant list. A point in a
polytope is in the convex hull of an affinely independent subset of
the vertices, by eliminating affine dependences from a representation.
We can take barycentric coordinates on the first closed simplex in a
finite enumeration containing the point. This also preserves periodicity.

\begin{lemma}\label{lem:closure}
For $T>0$ the transition paths of the hull laws on $[0,T]$ form a
compact set for uniform convergence. Their endpoints are the closure
of the endpoints from piecewise constant listed laws. In the maximum
absolute row sum norm let $P_k(T)$ be the largest norm of a product of
$k$ factors $\Id+(T/k)A_i$. Then
\begin{equation}\label{eq:euler}
 \abs{M(T)-P_k(T)}\le\frac{\ee^{BT}B^2T^2}{2k}
\end{equation}
with $B$ chosen for this norm.
\end{lemma}

\begin{proof}
The transition paths and the primitives starting at zero of all
simplex coefficients are uniformly bounded and equi-Lipschitz.
From any sequence we may thus extract a uniformly convergent
subsequence in all components. Every interval average of the limiting
primitive's derivative lies in the simplex. This holds almost everywhere
for the derivative itself by differentiation. The coefficients converge
against step functions by convergence of the primitives, hence against
continuous tests by uniform approximation. Together with uniform
convergence of the paths this gives the integral equation for the limit
on each subinterval.

On a cell of length $h=T/k$ the difference between the transition
and $\Id+\int_{\rm cell}A$ has norm at most
$\ee^{Bh}(Bh)^2/2$. Applying the listed matrices in succession for
the fractions of the cell given by the average coefficients preserves
the integral. The two transitions therefore differ by at most
$\ee^{Bh}(Bh)^2$. Telescoping over the cells costs at most
$k\ee^{BT}(Bh)^2$ at the endpoint. This proves density.

For \eqref{eq:euler} only one approximation is needed. The norm of
each first-order factor is at most $\ee^{Bh}$. The product of these
factors for arbitrary cell averages is a convex combination of listed
Euler products by multilinearity. Conversely any listed Euler product
approximates the transition with the same successive constant modes.
Telescoping the single approximation in both inequalities gives
\eqref{eq:euler}.
\end{proof}

\subsection{Lower bounds from periodic laws}
An upper bound from \eqref{eq:inf} is useful without knowing a
convergence rate if we can also enumerate arbitrarily sharp lower
bounds. Write $\rho$ for spectral radius. The periodic formula
\eqref{eq:period} is a continuous-time counterpart of the
Berger--Wang formula for products \cite[Theorem~1]{Breuillard}.

It also follows from Chitour et al.\ \cite[Eq.~(3) and Theorem~1]{CDHMS}
with identity jumps, zero minimum dwell time and the given finite
list of flows. The exponent is finite by the exponential norm bound.
One hold gives the spectral abscissa term, and a final switching
instant includes the last hold of any finite word. Continuity in
the durations permits positive rational times, and
Lemma~\ref{lem:closure} gives the same exponent for measurable laws.
We give a trace proof that also establishes boundedness on irreducible
blocks of exponent zero.

\begin{proposition}\label{prop:periodic}
For every finite real list,
\begin{equation}\label{eq:period}
 \lambda=\sup_W \frac{\log \rho(W)}{T_W},\qquad
 W=\ee^{t_l A_{i_l}}\cdots\ee^{t_1 A_{i_1}},\quad
 T_W=\sum_{j=1}^l t_j,\quad l\ge1,\quad t_j\in\Q_{>0}.
\end{equation}
The exponent is the maximum of the diagonal exponents in any common
upper block triangular form. On an irreducible list of exponent zero
all transitions are bounded by a common constant.
\end{proposition}

\begin{proof}
We prove the statement on blocks first, then a boundedness criterion
on each irreducible block, and finally \eqref{eq:period}.

\step{Step 1. Diagonal blocks}
The blocks of a transition on the diagonal give the lower bound.
If $a$ exceeds every diagonal exponent, all the diagonal transitions
after subtracting $a\Id$ from each matrix are bounded uniformly on all
intervals by \eqref{eq:inf}. Variation of constants expresses the full
transition as a sum of ordered integrals with diagonal transitions
between strictly upper block factors. For $b$ blocks a product with
$b$ such insertions is zero. Terms with $j<b$ insertions are bounded
by $C^{j+1}B_1^j t^j/j!$, where $C$ bounds the diagonal evolution
and $B_1$ bounds the strictly upper part. Thus the shifted exponent
is at most zero. Letting $a$ decrease proves the equality.

\step{Step 2. Boundedness}
Consider an irreducible list on $\R^r$, meaning it has no nonzero
proper common invariant subspace. Let $\cS$ be all products of flows
of nonnegative real durations, including $\Id$. Suppose that
$\rho(Z)\le1$ for all $Z\in\cS$. The algebra $V=\Span_{\R}\cS$ acts
irreducibly, since invariance under flows gives invariance under the
generators by differentiation at zero.

The pairing $(Z,W)\mapsto\tr(ZW)$ on $V$ is nondegenerate.
If $\tr(ZW)=0$ for every $W\in V$, the traces of all positive powers
of $ZW$ also vanish, since $W(ZW)^{j-1}\in V$. Thus $ZW$ is nilpotent
by Newton's identities. If $Zu=v\ne0$, then $Vv=\R^r$ by
irreducibility and $\Id\in V$. Some $W\in V$ has $Wv=u$, whence
$ZWv=v$, a contradiction. Now choose a basis $W_j$ of $V$ from
$\cS$. For every $Z\in\cS$, $\abs{\tr(ZW_j)}\le r$. Injectivity of
the trace coordinates gives boundedness of $\cS$, also for hull
transitions by Lemma~\ref{lem:closure}. At exponent zero the required
spectral bounds hold by repetition of each product.

\step{Step 3. Periodic approximation}
Repetition also bounds each term of \eqref{eq:period} by $\lambda$.
Subtract the supremum on the right of \eqref{eq:period} times $\Id$
from each matrix. All products of the shifted flows have spectral
radius at most one by continuity in their durations. By successive
restriction and passage to quotients there is a common upper block
triangular form with irreducible diagonal lists. The spectral bound
passes to each diagonal product. Step~2 bounds all diagonal transitions
and Step~1 gives shifted exponent at most zero.
\end{proof}

For rational input the supremum in \eqref{eq:period} can be approximated
from below by a computable increasing sequence of rational bounds. Here is a version using only scalar strict comparisons.
For any invertible $n\times n$ matrix $W$,
\begin{equation}\label{eq:tr}
 \rho(W)=\sup_{j\ge1}\left(\abs{\tr(W^j)}/n\right)^{1/j}.
\end{equation}
Indeed after division by $\rho(W)^j$, the trace is
$\sum_{\nu} m_\nu \zeta_\nu^j+o(1)$ for distinct unit complex
eigenvalues $\zeta_\nu$ of $W/\rho(W)$ with multiplicities $m_\nu$.
The Ces\`aro mean of its squared modulus tends to
$\sum_\nu m_\nu^2>0$ by summing geometric series. Along a subsequence
the normalized modulus is bounded below, and the upper bound is $n$.

By \eqref{eq:period} and \eqref{eq:tr}, we can certify
$\lambda>q$ for rational $q$ by searching for
$W,j$ with $\abs{\tr(W^j)}>n\ee^{jqT_W}$. For $\lambda<q$ we search
for $N,k$ for which $P_k(N)$ plus the error in \eqref{eq:euler}
is less than $\ee^{qN}$. The exponential series with its factorial
tail bound gives rational enclosures of arbitrary precision in both
searches. For example, once consecutive absolute terms are in ratio
at most $1/2$, twice the first omitted term bounds the tail. Dovetailing
these searches over $q$ gives an interval of any requested positive
rational width containing $\lambda$. This proves uniform computability
and the upper complexity bounds in Theorem~\ref{thm:decision}.

For rational affine parameters we may take $B$ uniform on the cube.
Run both strict tests also on closed rational boxes intersected with
the cube, enclosing entries by interval arithmetic. With $N,k$ or
$W,j$ fixed, finite sums and products converge to their point values
on shrinking boxes, and the series tails can be bounded uniformly.
Thus every strict inequality true at a point is certified on some
relative neighborhood. Enumerate the open interiors of the successful boxes in $\R^p$,
allowing the closed boxes to extend past the sides of the cube.
Their intersections with $I^p$ cover the required strict sign set
and contain no other points. Hence the UES region is effectively
open. The complement of the zero set is the union of the two
effectively open strict sign sets, proving necessity in
Theorem~\ref{thm:regions}.

\subsection{Constant norm and the original switching laws}
In a nonincreasing norm a single trajectory of constant positive norm
for the convexified system obstructs UES. A listed law need never
achieve exact equality. The next lemma gives the listed witness we
will use.

\begin{lemma}\label{lem:contact}
Suppose a norm $N$ is nonincreasing for every listed flow. UES fails
if and only if there is a hull law and a solution with $N(x(t))=1$
for all $t\ge0$. In that case there is a locally piecewise constant
listed law and a solution with $N(x(t))\ge3/4$ for all $t\ge0$.
\end{lemma}

\begin{proof}
All hull transitions are contractions by Lemma~\ref{lem:closure}.
If UES fails, the maximum transition norm over hull laws on $[0,j]$
equals one for every positive integer $j$ by \eqref{eq:inf} and
compactness. An attaining unit vector has norm one throughout that
interval. A diagonal subsequence in the compactness argument of
Lemma~\ref{lem:closure}, also taking limits of the initial vectors,
gives the stated motion on the half-line.

Conversely such a motion precludes strict contraction at any horizon.
On each $[j,j+1]$, $j\in\N$, approximate its transition in the
operator norm of $N$ by listed holds with error at most $2^{-j-3}$.
Use the same initial vector and concatenate these finite laws.
Contraction bounds the error at every integer by the sum $1/4$.
Monotonicity gives the lower bound also between integers.
\end{proof}

In fact convergence to zero for every listed law and every initial
state is equivalent to UES without a norm hypothesis. At positive
exponent, \eqref{eq:period} gives a listed law with a period map
of spectral radius greater than one. Its powers cannot tend to
zero on every real basis vector. At zero,
choose an irreducible diagonal block of exponent zero in
Proposition~\ref{prop:periodic}. With its bounded transition semigroup
$\cS$ including $\Id$,
\begin{equation}\label{eq:extremal}
 N(x)=\sup_{Z\in\cS}\norm{Zx}_2
\end{equation}
is a finite, equivalent, nonincreasing norm. To lift a witness from Lemma~\ref{lem:contact}, use its initial
value on that block and zeros elsewhere. The later blocks remain
zero by triangularity, so the projection to the chosen block stays
away from zero.
Boundedness of the entire semigroup is a separate matter, as the
single generator $\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$
shows.

We apply Lemma~\ref{lem:contact} to matrices with a prescribed loss
of energy. Suppose $u$ ranges over a compact polytope and set
\begin{equation}\label{eq:damping}
 G(u)=
 \begin{pmatrix} K(u)&-C(u)\tp\\ C(u)&D(u)-\Id \end{pmatrix},
 \qquad K(u)\tp=-K(u),\quad D(u)\tp=-D(u),
\end{equation}
with affine dependence on $u$. We list the matrices at the vertices.
A hull law can always be represented by a measurable $u$ by the
simplex argument preceding Lemma~\ref{lem:closure}. For a solution
$(x,y)$ the derivative of the squared norm is $-2\norm{y}_2^2$.
Consequently a constant-norm solution, called \emph{lossless}, has
$y=0$ throughout by continuity. Its remaining equations are exactly
\begin{equation}\label{eq:output}
 \dot x=K(u)x,\qquad C(u)x=0\quad\text{almost everywhere}.
\end{equation}
We also use \eqref{eq:damping} in orthonormal coordinates of a
specified inner product.

For a periodic hull law of period $T$, exponential decay fails exactly
when the period map has spectral radius one. Indeed its norm is at
most one, and spectral radius less than one gives exponential decay
of powers, with bounded evolution between multiples of $T$. An
eigenvector for an eigenvalue of modulus one has constant Hermitian
norm at period endpoints, hence throughout. Its real and imaginary
parts have nonincreasing norms, so a nonzero one gives a real
lossless solution. Conversely a nonzero lossless solution on the
half-line precludes decay for that law.

%% file: sections/rank.tex
\section{Rank-one changes at an optimal transition}\label{sec:rank}
The equality case of a contraction estimate can persist when a matrix
is changed. We prove Theorem~\ref{thm:rank} using a scalar endpoint
objective, which avoids any smoothness assumption on the norm in
\eqref{eq:extremal}.

Let $\cK$ be a nonempty compact convex set of real $n\times n$
matrices, $x_0\in\R^n$, $q\in\R^{1\times n}$ and $T>0$. We consider
\begin{equation}\label{eq:objective}
 \max\{q\Phi_A(T)x_0:A\colon[0,T]\to\cK\text{ measurable}\}.
\end{equation} The proof of
Lemma~\ref{lem:closure}, using the primitive of $A$ itself, gives a
maximizer. A rank-one perturbation $bc\tp$ contributes a product
$(pb)(c\tp x)$ to the first variation, with $x$ the state and $p$
the adjoint row. This factorization occurs, for example, in the
three-dimensional analysis of Chitour, Gaye and Mason
\cite[\S5.2, Eq.~(17)]{CGM}. To change a maximizer by a finite
amount we apply the first variation twice, at successive optima.
We need no isolation of the zeros of either factor.

\begin{lemma}\label{lem:replace}
Suppose $A$ attains \eqref{eq:objective}. Let $D(t)$ be measurable
and suppose that
almost everywhere
\begin{equation}\label{eq:relative}
 \rank D(t)\le1,\qquad A(t)+D(t)\in\cK,\qquad
 A(t)-\delta D(t)\in\cK\quad\text{for some }\delta>0
\end{equation}
where $\delta$ may depend on $t$. Then $A+D$ is also a maximizer
for the same $x_0,q,T$.
\end{lemma}

\begin{proof}
Write $x(t)=\Phi_A(t)x_0$ and $p(t)=q\Phi_A(T,t)$. At almost every
time we have
\begin{equation}\label{eq:mp}
 p(t)(B-A(t))x(t)\le0\qquad (B\in\cK).
\end{equation}
Indeed on a measurable subset $S$ replace $A$ by
$(1-\theta)A+\theta B$, where $0\le\theta\le1$. Variation of
constants gives the change of objective as
\[
 \theta\int_S p(t)(B-A(t))x(t)\,dt + O(\theta^2).
\]
The remainder follows by one further substitution, since both
transition families are bounded on $[0,T]$. Optimality for every $S$
gives the inequality for each fixed $B$. Taking a countable dense set
and then its closure gives \eqref{eq:mp} simultaneously. By the two
directions in \eqref{eq:relative}, $pDx=0$ almost everywhere.

Let $E=\{t:p(t)D(t)=0\}$, where the equality is of rows. For
$A_1=A+\One_E D$ the row $p$ still solves $\dot p=-pA_1$ with
$p(T)=q$. Thus $q\Phi_{A_1}(T)x_0=p(0)x_0$ and $A_1$ is optimal.
Its state $x_1$ may differ from $x$. On the complement of $E$ we
still have $A_1=A$. Applying \eqref{eq:mp} to $A_1$ gives
$pDx_1=0$ there. Since $pD\ne0$ and $\rank D\le1$, the row $pD$
spans the row space of $D$. Hence $Dx_1=0$ there. The state $x_1$
therefore solves the equation for $A+D$ as well, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Take a simultaneous invariant flag with irreducible diagonal
factors for the vertex union. Every $A_j(s)$ is a convex combination
of its vertex values, hence has the same block structure. Rank at most
one passes to the diagonal blocks. At a relative interior point $s$
with $\lambda(s)=\Lambda$, some block has exponent $\Lambda$ for the
fixed list at $s$, by Proposition~\ref{prop:periodic}. The exponent
of the union on this block is also $\Lambda$ by inclusion in the
convex hull and the same proposition.

On that block subtract $\Lambda\Id$ from each generator. Use
\eqref{eq:extremal} for the shifted union and take $\cK$ to be its
convex hull. Every transition is contractive in $N$. On each
$[0,T]$ some hull law for the shifted list at $s$ has norm one by
Lemma~\ref{lem:contact}. Choose a unit initial vector $x_0$ attaining
this norm and a norm-one supporting row $q$ at the endpoint.
Then $q\Phi(T)x_0=1$ is maximal over $\cK$.

Fix $s'\in P$ and write the law using measurable simplex weights
$a_j(t)$. Change one summand at a time from parameter $s$ to
parameter $s'$, keeping the weights. The change on the block is
the restriction to that diagonal block of
\[
 D_j(t)=a_j(t)(A_j(s')-A_j(s)).
\]
Since $s$ is relatively interior, $s-\delta(s'-s)\in P$ for a
sufficiently small $\delta>0$. Thus \eqref{eq:relative} holds at
each substitution, including after earlier summands have changed.
By Lemma~\ref{lem:replace} the objective is still one for a law on
the shifted list at $s'$. This holds at every $T$, hence the shifted
block exponent there is zero. No fixed list can have exponent larger
than the union's, so $\lambda(s')=\Lambda$.

If $\Lambda\le0$, the exponent of the vertex union of any face
containing a zero is at least zero by convexification and at most
$\Lambda$ by inclusion. Apply the result on the smallest face
containing the point. The point lies in its relative interior, so
that entire face has exponent zero.

Conversely, for each nonempty face $F$ in the prescribed union
choose an affine form $l_F\ge0$ on $P$ vanishing exactly on $F$.
One may sum the slacks of the defining inequalities tight throughout
$F$, using $l_P=0$. Indeed at a relative interior point of $F$ all
other inequalities are strict. The intersection of the tight
equalities with $P$ is therefore a face with that same point in
its relative interior, hence equals $F$. Rational inequalities suffice
for rational $P$. Take the scalar generators $-l_F(s)$. Their
exponent is $-\min_F l_F(s)$, attained by a constant law, and the
absolute value never increases. For the empty union take the single
generator $-1$.
\end{proof}

For a cube with $\Lambda\le0$ the face conclusion even holds when
the rank condition is imposed only on changes of a single coordinate.
From a zero in the relative interior of a face, vary each free
coordinate in turn. The union exponent for each of these segments
is at most zero and the starting coordinate is interior. This proves
the assertion on the whole face. In particular, if a rank-one line
has an interior zero and exhibits UES at another interior point,
then $\Lambda>0$, even if each fixed parameter gives bounded
transitions.

%% file: sections/relation.tex
\section{A compact relation with no prescribed start}\label{sec:relation}
Theorem~\ref{thm:rank} restricts zero sets under a joint growth
bound and rank-one changes. For the converse constructions of
Theorem~\ref{thm:regions} we first encode an arbitrary effectively
closed set in a relation. We will impose the rank restrictions when
we construct the matrices.
A path in a relation $R$ is a sequence of vertices with $a_j R a_{j+1}$
at every step. A cycle of length $l>0$ is a path of $l$ edges with
$a_l=a_0$, allowing repetitions. The first vertex is unrestricted.
This last feature is essential. In a stability test the initial vector
can encode an arbitrary intermediate configuration.

\subsection{One closed set suffices}
For fixed $p\ge1$ let $K_e$ be the effectively closed set with
index $e\in\N$ in the numbering of Section~\ref{sec:regions}.
Access to the printed boxes alone would not suffice to construct a
finite relation description or a rational affine family.
On a stream repeating one box covering only part of $I^p$, a terminating
procedure sees only a finite prefix. The same prefix can be followed by
a box covering $I^p$. Both streams are computable, yet their complements
differ, so one output cannot realize both.

To treat all indices with one relation, define
\begin{equation}\label{eq:slab}
 \begin{aligned}
 a_e&=2^{-e-1},\qquad b_e=3\cdot2^{-e-2},\\
 F_e(s)&=(a_e+(b_e-a_e)s_1,s_2,\ldots,s_p),\\
 K_*&=(\{0\}\times I^{p-1})\ \cup\ \bigcup_{e\ge0} F_e(K_e).
 \end{aligned}
\end{equation}
The closed slabs $F_e(I^p)$ are disjoint and accumulate only on the
included face. Enumerate the open gaps between them, including
the gap above $b_0$ relative to $I^p$. In parallel, dovetail the
simulations of all programs. For each $e$, map its printed open boxes
by the affine extension of $F_e$ and intersect them with
an open rational neighborhood of its slab missing all other slabs and
the face. This covers also the excluded endpoints of the slab.
Hence $K_*$ is effectively closed and $F_e^{-1}(K_*)\cap I^p=K_e$.

The usual halting problem suffices for the lower bounds. Finite
programs and their inputs can be effectively listed and simulated by
one interpreter. Halting is c.e., and a decider would lead to a
program which, on its own index, halts exactly when the decider for
that program on that index predicts nonhalting. Every c.e.\ predicate
reduces to halting by its defining program. Given any such program
and input, write a program that simulates this computation and
prints a single box containing $I^p$ upon halting. Otherwise it prints
nothing. Its index $e$ is computable from the finite description
without running the simulation. For $p=1$ we then have
\begin{equation}\label{eq:dyad}
 s_e=(a_e+b_e)/2\in(0,1),\qquad
 s_e\notin K_* \quad\Longleftrightarrow\quad
 \text{the program halts on the input}.
\end{equation}
Each $s_e$ is dyadic. Thus the real-variable classification and the
decision reduction can use the same fixed set.

\subsection{The comparison program}
We shall encode membership by existence of a path. We give the
construction for any effectively closed $K\subset I^p$ and later
use $K_*$. Write $\rho\in I^p$ for a parameter stored at each vertex
and required to be unchanged along edges.

\begin{proposition}\label{prop:graph}
Given $p$ and the index of a program enumerating $I^p\setminus K$,
one can effectively construct a relation defined by a finite union of
closed rational polyhedra in a product of two unit cubes. There is an
infinite path with parameter $\rho$ if and only if $\rho\in K$.
\end{proposition}

We prove the proposition in this subsection and the next two.
The problem of arbitrary starts is related to Turing machine
immortality \cite{Hooper}. We use recursive tests of shorter runs,
motivated by \cite[slide~12]{KO}, and an affine encoding of stacks
related to \cite[\S2]{Kari}. We give the transition rules and the
argument for real registers explicitly.

To keep comparisons away from the boundary, put
$z=(\One+\rho)/3$ and $K'=(\One+K)/3$ coordinatewise. The latter is
effectively closed in $I^p$ by mapping boxes and adding the open
exterior of $[1/3,2/3]^p$. We incorporate the given program into
a machine that starts on a blank tape and enumerates the tuples
\begin{equation}\label{eq:boxes}
 \begin{gathered}
 L\ge1,\quad h=2^{-L},\quad a_i,b_i\in h\Z,\quad
 0\le a_i<a_i+h<b_i,\quad b_i+h\le1,\\
 \prod_{i=1}^p[a_i,b_i+h]\ \cap\ K'=\varnothing .
 \end{gathered}
\end{equation}
For each candidate tuple, the program searches for a finite cover of
the closed box by
enumerated open boxes, dovetailing all searches. Subdivision at the
finitely many rational endpoints, with endpoints tested separately,
decides each finite cover question. Compactness gives completeness.
The program continues to take steps even if nothing is printed.
For any $z\in[1/3,2/3]^p\setminus K'$ a sufficiently fine grid in
an open neighborhood disjoint from $K'$ gives a tuple with
$z\in\prod_i(a_i+h,b_i)$.

In addition to its tape the program uses real registers $x_i,y_i\in I$.
For an emitted tuple the program writes each $a_i$ in $L$ binary
fractional digits, including trailing zeros. It uses these digits
in \emph{least significant first} order in $L$ successive updates
$x_i\mapsto(x_i+b)/2$, one digit $b$ per update. The $y_i$ are updated in the same manner
with the digits of $b_i$. A register with incoming value $u$ then
equals its target plus $hu$. Thus regardless of incoming values,
\[
 x_i\in[a_i,a_i+h],\qquad y_i\in[b_i,b_i+h].
\]
Allow the next instruction only if some $i$ satisfies $z_i\le x_i$
or $z_i\ge y_i$. These are closed linear guards with the same
continuation. The enumeration and the operations on the tape are
independent of the registers except for the possibility of blockage. If $z\in K'$, the test always passes. If $z\notin K'$,
a tuple as in \eqref{eq:boxes} with $z\in\prod_i(a_i+h,b_i)$
gives a test which always fails.
Thus in the latter case there is a finite bound $T$ on the number
of basic forward steps possible from the blank tape, uniform over
the initial comparison registers. We need no algorithm to obtain $T$
from a real $\rho$.

\subsection{Registers and transition rules}
The bound $T$ applies only to initialized computations. To enforce
it on paths starting anywhere, we interleave computations with
shorter initialized ones, and undo their effects exactly.

For each of finitely many stacks encode the top symbol $a$ by
membership of a real register in $I_a=[a/B,(a+1)/B]$. Choose an
integer base $B$ large enough to assign distinct digits from
$0,\ldots,B-1$ with at least one unused digit between successive
assigned digits on each stack. A push is $P_a(u)=(a+u)/B$, and a
pop on $I_a$ gives $Bu-a$. The intervals are disjoint, including
their endpoints. A register may have an unreadable top or an arbitrary
tail. No transition requiring a particular symbol can use an
unreadable top.

Take a single-tape implementation of the enumeration with initial
state $q_0$ and finite control $q$. The additional updates and
comparisons need only finitely many instruction types since $p$
is fixed and the loop counters can be kept on the tape.
Two work stacks
simulate a tape. Their tops are the nearest left cell and the current
cell, respectively. Reading and removing a cell at the bottom marker
$\#$ yields a blank and leaves the marker. For a right move remove
the current cell and push the written symbol on the left stack. For
a left move remove the current cell, push the written symbol on the
right stack, then remove the nearest left cell and push it on the
right. A stationary move rewrites the current cell. The affine
updates of the comparison registers and the guarded test are finite
additional instructions. All possible reads, including the marker
cases and the guards, give finitely many affine branches on closed
polyhedra. The graph of a composition with finitely many such tests is
of this form by substitution on each branch.

A separate history stack records at each basic step its whole branch,
including the control states and the symbols read. Within the branch,
each prescribed update is injective, since the old top is known for
any pop and a binary update of a comparison register is injective.
Thus after the history digit is read and removed, reversing that
branch recovers the exact previous values. Initialization pushes
fresh markers on the work stacks and the history stack and starts
in $q_0$. In particular it leaves all $x_i,y_i$ as they were.
A child can start halfway through a batch of binary updates.

Two length stacks indexed by $i=0,1$ use the symbols $1,\#$, with
the same digit assignments. The symbol $1$ denotes a counter unit.
The remaining stack records return labels $(i,q,\pm)$. Assign the
positive labels separated digits below $B/2-1$ and their negative
partners the reflected digits $B-1-a$. All these independent
registers, the finite control, and $\rho$ lie in a fixed cube.

For $j=1-i$, the complete list of transitions is given in
Table~\ref{tab:machine}. Each new state of finite control, including
the stage of the computation, has its own rational code. Unmentioned
registers and $\rho$ are preserved. Reversal means interchange of the
two arguments of the entire guarded graph, with the indicated new
control labels. A \emph{call} pushes a return label and a
\emph{return} pops one.

\begin{table}[tb]
\caption{The two passes of a test on stack $i$, with $j=1-i$.}
\label{tab:machine}
\centering
\begin{tabular}{@{}clp{.65\linewidth}@{}}
\toprule
 & Transition & Guard and operation\\
\midrule
1 & $E_i\to L_{i,q_0}$ & Pop $1$ from $i$, push $\#$ on $j$, initialize.\\
2 & $L_{i,q}\to D_{i,q}$ & Require $\#$ on $i$.\\
3 & $L_{i,q}\to P_{i,q'}$ & Pop $1$ from $i$, push $1$ on $j$, execute one basic step $q\to q'$ including history.\\
4 & $P_{i,q}\to E_j$ & Require $1$ on $j$, push $(i,q,+)$.\\
5 & $X_j\to L_{i,q}$ & Require $1$ on $j$, pop $(i,q,+)$.\\
6 & $D_{i,q}\to E_j$ & Require $1$ on $j$, push $(i,q,-)$.\\
7 & $X_j\to\bar P_{i,q}$ & Require $1$ on $j$, pop $(i,q,-)$.\\
8 & $\bar P_{i,q'}\to D_{i,q}$ & Reverse row 3.\\
9 & $D_{i,q_0}\to X_i$ & Reverse row 1.\\
\bottomrule
\end{tabular}
\end{table}

Figure~\ref{fig:passes} shows how row 2 separates the passes. A test
of the accumulated length on $j$ occurs after each forward step and
before each reverse step. Row~2 requires only the marker. In particular
the program may be unable to take another step when the length has
just been exhausted.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth,
  state/.style={draw,rounded corners=2pt,minimum height=7mm,minimum width=11mm},
  edge/.style={->,semithick},child/.style={edge,dashed}]
\node[state] (E) at (0,0) {$E_i$};
\node[state] (L) at (4,0) {$L_i$};
\node[state] (P) at (9.5,0) {$P_i$};
\node[state] (X) at (0,-2.25) {$X_i$};
\node[state] (D) at (4,-2.25) {$D_i$};
\node[state] (B) at (9.5,-2.25) {$\bar P_i$};
\draw[edge] (E)-- node[above,font=\small]{initialize} (L);
\draw[edge] (L)-- node[above,font=\small]{one step, $r\mapsto r+1$} (P);
\draw[child] (P.north) to[out=115,in=65] node[above,font=\small]{test $r+1$ on $j$} (L.north);
\draw[edge] (L)-- node[right,font=\small]{marker on $i$} (D);
\draw[child] (D.south) to[out=-65,in=-115] node[below,font=\small]{test $r+1$ on $j$} (B.south);
\draw[edge] (B)-- node[below,font=\small]{undo, $r+1\mapsto r$} (D);
\draw[edge] (D)-- node[below,font=\small]{restore} (X);
\end{tikzpicture}
\caption{Dashed arrows include the entire child call and return.}
\label{fig:passes}
\end{figure}

In the diagram $r$ counts the transferred units before a step.
The figure suppresses the program state, which is restored by each
completed child call. For example, a body on $1^3\#$ transfers
two units. Its successive child lengths are $1,2$ in the forward
pass and $2,1$ in the reverse pass. Only $q_0$ is used at
initialization and restoration.

The graph has an exact reversal symmetry. Reverse a path, interchange
$E,X$, interchange $L,D$ and $P,\bar P$, and replace the return
register $u$ by $1-u$. This is again a path, since
$1-P_a(u)=P_{B-1-a}(1-u)$ and rows 1 and 3 have their full reverse
rows. No other real register changes under this symmetry.

\subsection{Excluding paths begun in the middle}
Starting at $E_i$ with depth zero, add one on each call and
subtract one on each return. A \emph{completed body} is a
finite path from that entry to the first $X_i$ at depth zero,
with depth nonnegative throughout. Only calls and returns switch
the stack index. Hence between a call and the return that first
restores its preceding depth lies a completed child body.
No internal return is unmatched. We first analyze these finite paths, then prove
that matching is unavoidable on a bi-infinite path outside $K$.

\begin{lemma}\label{lem:body}
Every completed body starts with a prefix $1^n\#$ on $i$, $n\ge1$,
and restores all registers exactly. Apart from nested bodies it
performs $n-1$ genuine forward steps from initialization and their
inverses. For $\rho\in K$ a body exists for every such prefix and
all other incoming registers. For $\rho\notin K$ completion requires
$n\le T+1$.
\end{lemma}

\begin{proof}
Induct on the length of a completed body. Each shorter completed
child restores all registers, so its return must read the pushed
label. After deleting the child and cancelling this push and pop,
row 1 has reserved one unit on $i$, row 3 transfers one unit per
step, and row 2 is possible only at the marker. Thus the initial
prefix is $1^n\#$ and there were $n-1$ forward steps, each from
the initialized computation resumed after its children. The fresh
marker on $j$ is now covered by $n-1$ units. Row 8 removes one at
a time and row 9 requires the marker exposed. The history branches
are therefore reversed exactly, restoring even the comparison
registers. Reversal of row 1 removes the fresh markers and restores
the reserved unit. This gives the bound when $\rho\notin K$.

If $\rho\in K$, use induction on $n$. At $n=1$ rows 1, 2 and 9
suffice. Otherwise take $n-1$ genuine steps, crossing at the marker,
then undo them. At the $r$th forward step and just before its inverse
the child starts on $1^r\#$ with $1\le r<n$. The induction hypothesis
applies regardless of the values of the interrupted registers.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:graph}]
For $\rho\in K$, Lemma~\ref{lem:body} gives paths of unbounded length.
The finite union of closed graphs is compact, so taking a diagonal
limit on finite initial segments gives an infinite path.

Suppose $\rho\notin K$. We first bound the time from any entry
to completion or blockage. For a prescribed prefix $1^n\#$ with
$n\le T+1$, induction on $n$ gives a uniform bound. There are at
most $n-1$ forward and $n-1$ reverse steps. Every child starts on a
shorter prefix above the new marker, and a completed child restores
everything by Lemma~\ref{lem:body}. When a completed child exits, the only possible return is the one
specified by the label just pushed, since the intervals of distinct
digits are disjoint. For instance
$b_n=5+2n(4+\max_{1\le r<n} b_r)$ bounds the body length, with
empty maximum zero. For an arbitrary incoming register, including
an infinite string of units, at most $T$ forward steps can be
completed. Indeed after every returning child the initialized
computation has resumed unchanged. More precisely, before a first
putative step $T+1$ the $r$th forward step starts a child with a
prefix of length $r\le T$ above the fresh marker. By the preceding
induction that child either blocks in bounded time or finishes and
restores the interrupted computation. Thus step $T+1$ cannot occur.
After a crossing there are at most $T$ reversals, again with child
lengths at most $T$. This gives a uniform bound from all entries,
also when $T=0$.

An infinite forward path would give a bi-infinite one by taking a
diagonal limit of translates on larger and larger centered windows.
On that path every call is matched by a return within bounded
distance. The reversal symmetry gives the same assertion backwards
from every return. These are the ordinary matches of parentheses,
since all internal pairs are nested and the first return to the old
depth is unique. Their lengths are bounded, so each pair lies in
a maximal pair.

Contract each maximal pair, including its body, to a single step.
The walk is still bi-infinite, and no $E$ or $X$ remains, since an
entry follows a call and an exit precedes a return. Positive calls
have become $P_{i,q}\to L_{i,q}$ and negative calls
$D_{i,q}\to\bar P_{i,q}$. Each preserves the registers and requires
$1^r\#$ on $j$ for $1\le r\le T+1$. Now $i$ stays fixed. There is
at most one crossing from $L$ to $D$. An infinite forward tail in
$L,P$ adds a unit to the same tested prefix at each step, contradicting
the bound $T+1$. A tail in $D,\bar P$ removes a unit after each test,
which is impossible from the first finite tested length. This excludes
both possibilities.
\end{proof}

\subsection{Bounded polynomial edges}
We record two conversions for the differential equations. First
take a direct product with a point on the unit circle, updated by
\begin{equation}\label{eq:nocycle}
 (u,v)\longmapsto \tfrac15(3u-4v,4u+3v).
\end{equation}
Every path lifts, and there are no cycles. Indeed a cycle would make
$(3+4\ii)/5$ a root of unity. Its sum with its inverse would then
be a rational algebraic integer, whereas $6/5$ is not an integer.
Equivalently the sums of the $j$th powers and their inverses are
monic integral polynomials of degree $j\ge1$ in $6/5$ by the
two-term recurrence, and none can equal $2$.

Second, write the defining conditions as polynomial equalities with
bounded witnesses. A weak inequality $P\ge0$ on a box of unit
coordinate bounds is $P=Lw^2$ with $\abs w\le1$, for an integer
$L\ge1$ exceeding the sum of absolute coefficients. For a union
use selectors $\epsilon_i^2=\epsilon_i$, $\sum_i\epsilon_i=1$,
multiplying each branch equation by its selector. Every monomial
product can be computed by successive quadratic equations with
auxiliary values in $[-1,1]$. The original bounds on coordinates are
included. Store the witnesses for an incoming edge at its destination
and ignore the source's witnesses in that edge test. For each
coordinate $x$ of the resulting vertex include a companion $y$ and
$x^2+y^2=1$ at both ends. Every path and cycle lifts by choosing
the incoming witnesses, using arbitrary bounded values at a free
initial vertex. Projection gives the reverse implication.

We have thus obtained a fixed list of rational polynomial equations
\begin{equation}\label{eq:F}
 F(a,b)=0,\qquad a,b\in\R^k ,
\end{equation}
whose real solutions lie in $[-1,1]^{2k}$. We discard identically
zero components. We may take the equations quadratic or of lower degree. In each vertex $p$ designated
coordinates $\rho_i$ lie in $I$ on edges, with
$\rho_i(a)=\rho_i(b)$. These coordinates can be ordered first.
For the relation of Proposition~\ref{prop:graph} with
\eqref{eq:nocycle}, infinite paths of parameter $\rho$ exist exactly
on $K$ and there are no cycles. We shall also use \eqref{eq:F} for
general bounded polynomial relations with the same parameter
convention, in which case cycles are allowed.

%% file: sections/finite.tex
\section{A direct realization by finitely many matrices}\label{sec:finite}
We first show how to pass from the compact relation to ordinary
differential equations when several controls are available. This gives
a shorter proof of the general decision result and explains the role
of intermediate hull values in the two-matrix construction.

\begin{proposition}\label{prop:finite}
Given \eqref{eq:F} of degree at most two, there is an effective
rational affine list with symmetric part $-\Pi$ for a fixed orthogonal
projection, such that at $s\in I^p$ UES fails exactly when there is
an infinite path of parameter $s$. Every listed transition of positive
duration is a strict Euclidean contraction. A periodic hull law failing
exponential decay exists exactly when there is a cycle of parameter $s$.
\end{proposition}

\begin{proof}
We specify $K,C$ in \eqref{eq:damping} and set $D=0$. First we
construct rows that read coordinates and switch which coordinates
may move. We then use bounded controls to impose the edge constraints
at successive half-turns.

\step{Step 1. Rotations and outputs}
Use coordinates $h,c,w$ and $2k$ pairs $(r_i,d_i)$, with
\[
 \dot h=0,\qquad \dot c=-w,\quad \dot w=c,\qquad
 \dot r_i=-v_i d_i,\quad \dot d_i=v_i r_i.
\]
Group the first components into columns
$U=(r_1,\ldots,r_k)\tp$ and $V=(r_{k+1},\ldots,r_{2k})\tp$.
For each coordinate $x_j$ other than $h$, use a control $u_j$,
and include in $Cx=0$ the rows
\begin{equation}\label{eq:read}
 x_j=u_j h,\qquad u_c c+u_w w=h,\qquad
 u_{r_i}r_i+u_{d_i}d_i=h .
\end{equation}
Require also $r_i=r_{k+i}=s_i h$ for $1\le i\le p$.
If $h=0$, \eqref{eq:read} gives the zero solution. Otherwise
normalize $h=1$. Then $c^2+w^2=r_i^2+d_i^2=1$ everywhere by
continuity, so $(c,w)=(\cos(t+\phi),\sin(t+\phi))$.

Write $v_i=v_i^+-v_i^-$ for nonnegative controls. Use nonnegative
$b_i^\pm$ and the rows
\[
 b_i^\pm h=\epsilon_i v_i^\pm w,\qquad
 \epsilon_i=1\ (i\le k),\quad \epsilon_i=-1\ (i>k).
\]
Thus $V$ is constant on each closed upper half-turn, since both
speeds vanish almost everywhere where $w>0$. Likewise $U$ is
constant on each closed lower half-turn.

\step{Step 2. Tests at the endpoints}
For each component $F_j$ form $L_j^+$ from $F_j(U,V)$ by replacing
$1$ by $h$, linear terms by their coordinate expressions and
$r_i r_l$ by $u_{r_i}r_l$. Use $F_j(V,U)$ for $L_j^-$. With signed
controls $a_j^\pm$ impose
\begin{equation}\label{eq:gate}
 L_j^+=a_j^+(h-c),\qquad L_j^-=a_j^-(h+c).
\end{equation}
Take as control polytope the box of absolute bounds
$B_0=\max(3,2\max_j\sum\abs{\operatorname{coeff} F_j})$,
respecting every specified nonnegativity condition and using zero
for an empty maximum. All equations are linear in the state with
affine control coefficients. Hence the vertices give the required
finite list.

After normalization, \eqref{eq:gate} gives
$\abs{F_j(U,V)}\le B_0(1-c)$ and $\abs{F_j(V,U)}\le B_0(1+c)$
almost everywhere. These continuous inequalities hold everywhere.
Consequently $F(U,V)=0$ when $c=1$, and $F(V,U)=0$ when $c=-1$.
There is no evaluation of a measurable control at an isolated time.
The constant block in each half-turn carries the destination to the
next source. Starting at the first $c=1$ therefore gives an infinite
path from any nonzero lossless half-line solution.

\step{Step 3. Realizing a path}
Start at $c=1$ with $(U,V)=(a_0,a_1)$ for a path $(a_j)$.
At $c=-1$ require $(V,U)=(a_1,a_2)$ and continue alternately.
Represent a scalar $r$ by $(\cos\psi,\sin\psi)$ with
$\psi=\arccos r\in[0,\pi]$. In each half-turn of length $\pi$,
the phase advances at unit speed. Hold the data angles fixed during
the first and last thirds and interpolate the changing data angles
linearly during the middle third. Their speeds have absolute value
at most three. The unchanged parameter coordinates
satisfy their rows throughout. The coordinate controls and the
nonnegative speed parts satisfy Step~1, with $b_i^\pm$ given by
the equations there.

On the upper half-turn, $F(U,V)=0$ throughout the first third
starting at $c=1$, and $F(V,U)=0$ throughout the last third
ending at $c=-1$. Outside the first third $1-c\ge1/2$, and
outside the last third $1+c\ge1/2$. The roles reverse on the
lower half-turn. Thus every nonzero numerator in \eqref{eq:gate}
has denominator at least $1/2$.
Set $a_j^\pm$ equal to the quotient then and to zero for a zero
numerator.
All controls are admissible. By Lemma~\ref{lem:contact} and
\eqref{eq:output}, existence of the path is equivalent to failure
of UES.

\step{Step 4. Strictness and periods}
On a positive interval $u_c=\cos(t+\phi)$ almost everywhere for
a nonzero lossless solution. This is impossible for a countably
valued control, in particular for vertex controls. A non-strict
transition would preserve the norm of a unit vector, giving just
such a solution. For a periodic hull law failing decay, take periodic
control representatives and a real lossless motion as in
Section~\ref{sec:growth}. By \eqref{eq:read} the normalized state
is periodic. Its period is a multiple of $2\pi$ and the successive
vertices give a cycle. Conversely a cycle repeated twice restores
the order of the blocks. The interpolation and all control choices
can then be repeated periodically.
\end{proof}

Applying Proposition~\ref{prop:finite} to $K_*$ with
\eqref{eq:nocycle} proves the three completeness statements for finite
lists by \eqref{eq:dyad}. It also proves sufficiency for the two
parameter-set classifications without the two-matrix restriction.
The number of independent controls in \eqref{eq:read} grows with
the vertex dimension. For two matrices the hull is a segment, so
we must recover all these data from one measurable scalar function.

%% file: sections/pulses.tex
\section{Encoding an edge by one scalar input}\label{sec:pulses}
For a pair of matrices we write the convexified generator as an
affine function of $0\le v\le1/2$. Our first task is to construct
a skew-symmetric linear system with fixed linear outputs whose motions
with zero output describe paths of \eqref{eq:F}. The parameter $\rho$
is still free. We state the properties needed later, including the
linear functions used to fix $\rho$ by matrix entries.

\begin{theorem}\label{thm:scalar}
For every bounded polynomial relation \eqref{eq:F} with the designated
coordinates of Section~\ref{sec:relation}, one can effectively construct
a rational skew-symmetric pencil $K(v)$ and a fixed rational matrix $C$
with the following properties.
\begin{enumerate}
\item For any interval of positive length and any measurable input
$v$ taking values in $[0,1/2]$, the space
of solutions of
\begin{equation}\label{eq:scalar}
 \dot T=K(v)T,\qquad CT=0
\end{equation}
has dimension at most one. A distinguished coordinate $h_T$ has
zero row and column in $K(v)$ and is nonzero on every nonzero such
solution. If a nonzero solution exists, $v$ is nonzero almost
everywhere and is not essentially countably valued on any subinterval.
\item Each nonzero solution determines a constant parameter $\rho\in I^p$.
For each $\rho$, a solution on $[0,\infty)$ with $h_T=1$ and that
parameter exists for some input exactly when there is an infinite
path of parameter $\rho$. For each $t_0>0$, such a half-line solution
exists for some input of period $t_0$ exactly when $t_0=l\pi$ for
an integer $l\ge1$ and there is a cycle of length $l$ of parameter
$\rho$.
\item On solutions normalized by $h_T=1$, fixed rational linear
functions of $T$ give a column $P$, a scalar $z$, and $p$ plane vectors
$r_i$ with
\begin{equation}\label{eq:tools}
 \begin{aligned}
  \dot P&=AP+v b_* z,&\qquad \dot z&=-v b_*\tp P,\\
  r_i&=(\cos L_i\theta,\sin L_i\theta)\tp,& \theta&=t+\phi .
 \end{aligned}
\end{equation}
Here $\phi$ is a real constant, $z\ne0$ almost everywhere,
$A$ is rational skew-symmetric,
$b_*$ is rational and the $L_i$ are distinct positive even integers.
There are rational linear images $E_i$ of $r_i$ with
$\dot E_i=AE_i$, $b_*\tp E_i=(r_i)_1$. Further fixed rational rows
give $\Delta^2$ and $\rho_i\Delta^2$ for a real function $\Delta$
nonzero almost everywhere.
\end{enumerate}
\end{theorem}

To prove Theorem~\ref{thm:scalar}, we first construct $P,z$ and
specify the possible functions $\ell P$ on arcs, for a fixed row
$\ell$.
Section~\ref{sec:motions} gives polynomial equations selecting those
arcs and proves a uniqueness statement over $\C$.
Section~\ref{sec:tensors} explains why that statement permits linear
outputs. The matrices will be chosen before $v$, and the only
test on a trajectory will be $CT=0$.

\subsection{A skew equation in derivative coordinates}
Write $k$ for the vertex dimension. Choose an even integer $d$ with
\begin{equation}\label{eq:d}
 d\ge\max\{4p+4,r(r+1)/2+3\},\qquad r=2k+2 .
\end{equation}
Set $H=d+1$ and take $m\ge H+k+2$, to be increased below. Put
$N=4m$, $L_i=12mi$ for $1\le i\le p$, and
\begin{equation}\label{eq:A}
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 A=\bigoplus_{\nu=1}^{d/2}\omega_\nu J,\qquad
 b_*=d^{-1}(1,0,\ldots,1,0)\tp ,
\end{equation}
where the first $d/2-p$ frequencies are $\omega_\nu=\nu/(4d)$ and
the remaining $p$ frequencies are $L_1,\ldots,L_p$ in order. Each
plane has the same pair of components $(1/d,0)$ in $b_*$.
Use two independent vector spaces with coordinates $x=(h,P,z)$,
$P\in\R^d$, and $q=(\tau,c,w)$. Their equations are
\begin{equation}\label{eq:chain}
 \begin{aligned}
 \dot h&=0,& \dot P&=AP+v b_* z,& \dot z&=-v b_*\tp P,\\
 \dot\tau&=0,& \dot c&=-w,&\dot w&=c.
 \end{aligned}
\end{equation}
Both generators are skew-symmetric. We will also allow complex
initial states, with $v$ always real and measurable in $[0,1/2]$.

The columns $b_*,A b_*,\ldots,A^{d-1}b_*$ are independent. In a complex
eigenbasis all components of $b_*$ are nonzero and the eigenvalues are
distinct, giving a Vandermonde matrix after row scalings. There is
therefore a rational row $\ell$ with
$\ell A^j b_*=0$ for $0\le j<d-1$ and $\ell A^{d-1}b_*=1$. The rows
$\ell A^j$ for $0\le j<d$ are independent too, as their products
with the column basis have ones on the antidiagonal and zeros above it.

For a smooth scalar function $f$ define the column of differential
operators $\cP$ and the scalar operator $\cL$ by
\begin{equation}\label{eq:jet}
 \ell A^j\cP f=f^{(j)}\quad(0\le j<d),\qquad
 \cL f=f^{(d)}-\ell A^d\cP f.
\end{equation}
Thus $\cP f$ represents the jet of $f$, its derivatives of orders
zero through $d-1$, in a fixed basis. By Cayley--Hamilton,
$\cL=\det(\partial\Id-A)$ with $\partial=d/dt$. If $f=\ell P$
is smooth on an interval in \eqref{eq:chain}, successive
differentiation in the row coordinates gives
\begin{equation}\label{eq:P}
 P=\cP f,\qquad vz=\cL f .
\end{equation}
The first $d-1$ rows give successive derivatives without any input
term, and the last gives the second equation. Conversely
\eqref{eq:P} implies the full equation for $P$. For real $P$ with
$\norm P_2<1$, taking $z=(1-P\tp P)^{1/2}$ also gives the $z$
equation by differentiating the constant energy.

\subsection{What the scalar input determines}
We need to compare two solutions for the same $v$ on an arbitrarily
short interval. We will obtain a rational function of $Z=\ee^{\ii t}$
from the input and use its coefficients at infinity. Write
$V_j=\cP(\ii j)$ and $\mu_j=\cL(\ii j)$ for the polynomial symbols.
For $\abs j\le N$,
\begin{equation}\label{eq:res}
 \mu_j\ne0,\qquad V_j=(\ii j\Id-A)^{-1} b_*\mu_j,\qquad \ell V_j=1 .
\end{equation}
Indeed the frequencies in \eqref{eq:A} avoid all these integers,
and the $P$ equation in \eqref{eq:P} applies to $\ee^{\ii jt}$.
For $1\le j\le N$ put
\begin{equation}\label{eq:freq}
 a_j=b_*\tp(j^2\Id+A^2)^{-1}b_*
     =d^{-2}\sum_{\nu=1}^{d/2}\frac1{j^2-\omega_\nu^2},
 \qquad D_j=a_j^{-1}.
\end{equation}
The low frequencies contribute at least $(d/2-p)/j^2$ inside the
sum, and the high frequencies contribute at worst $-p/(8j^2)$
since $L_i\ge3N$. Thus $a_j>0$. Each summand decreases strictly
on $[1,N]$ and $a_1<4$ since the low frequencies are at most $1/8$.
Consequently $D_j>1/4$ and the $D_j$ increase strictly.
For positive $l,j\le N$ we have
\begin{equation}\label{eq:cross}
 V_l\tp V_j=-\mu_l\mu_j\frac{l a_l+j a_j}{l+j}.
\end{equation}
In fact $b_*\tp(\ii j\Id-A)^{-1}b_*=-\ii j a_j$ by the plane blocks.
Since $A\tp=-A$, the two commuting resolvents in $V_l\tp V_j$ are
$(\ii l\Id+A)^{-1}$ and $(\ii j\Id-A)^{-1}$. Their product equals
their sum divided by $\ii(l+j)$, which gives \eqref{eq:cross}.

The missing coefficient at frequency $N-1$ in the next lemma will
allow us to determine a phase from the coefficient at $N-2$.

\begin{lemma}\label{lem:fourier}
Suppose $(P,z)$ solves the corresponding equations of
\eqref{eq:chain} on an open interval and
$f=\ell P=\sum_{j=-N}^N F_j Z^j$ is nonzero as a function.
Then $v,z$ are nonzero almost everywhere and $v^2$ agrees there with
a rational function $\mathcal U(Z)$. A highest frequency $j>0$
gives $\mathcal U(\infty)=D_j$, and a lowest frequency $-j<0$
gives $\mathcal U(0)=D_j$.
\begin{enumerate}
\item If $F_0=0$, both signs of frequency occur. For the same input
all solutions of this form with $F_0=0$ are proportional over $\C$,
and each is real up to a scalar.
\item If $F_NF_{N-2}\ne0$ and $F_{N-1}=0$, the coefficient of $Z^{-2}$
at infinity is, with $j=N-2$,
\begin{equation}\label{eq:second}
 2D_N\,\frac{F_j}{F_N}\frac{\mu_j}{\mu_N}\,
 \frac{j(a_N-a_j)}{(N+j)a_N}.
\end{equation}
In particular $\mathcal U$ determines $F_j/F_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bilinear energy $B=P\tp P+z^2$ is constant. The Laurent
polynomial $g=\cL f$ is nonzero by \eqref{eq:res}, and $vz=g$
almost everywhere. Its zeros are isolated, so
\begin{equation}\label{eq:rational}
 v^2=\mathcal U(Z)=\frac{g^2}{B-P\tp P}
 \quad\text{almost everywhere}.
\end{equation}
The leading terms give $D_j$ of \eqref{eq:freq} at infinity since
$V_j\tp V_j=-\mu_j^2 a_j$. The lowest terms at zero give the
other value using the conjugate identity for negative frequency.
Two rational functions agreeing almost everywhere on any arc agree
identically. In particular the conjugate solution, with coefficients
$\overline{F_{-j}}$, gives the same $\mathcal U$.

\parthead{1}
For a negative-only sum let $-l$ be the lowest frequency and $-j$
the highest. By conjugation the value at infinity must be $D_l$.
If $B\ne0$, the quotient there tends to zero. If $B=0$, the highest
terms give $D_j$, so $j=l$. A single frequency with $B=0$ gives
the constant quotient $D_j>1/4$, also impossible. Conjugation
excludes positive-only sums. All solutions under consideration now
have the same positive highest frequency, determined by $v^2$.
Cancelling this coefficient in two such sums leaves either zero or
a sum with a smaller highest frequency, which is impossible. If the
sum is zero, \eqref{eq:P} gives $P=0$ and $vz=0$ for the difference,
so $z=0$ by continuity and nonvanishing of $v$ almost everywhere.
This proves proportionality. The real and imaginary parts are
solutions, so a nonzero one spans the line.

\parthead{2}
The leading coefficient of $g^2$ is $F_N^2\mu_N^2$ and that of
$B-P\tp P$ is $F_N^2\mu_N^2a_N$. Both coefficients one degree
lower vanish. Two degrees lower the coefficients are
$2F_N F_j\mu_N\mu_j$ and $-2F_N F_j V_N\tp V_j$, respectively.
Dividing and using \eqref{eq:cross} gives \eqref{eq:second}.
All factors besides $F_j/F_N$ are fixed and nonzero.
\end{proof}

\subsection{Functions on a half-turn}
The scalar functions must satisfy three requirements. Their endpoints
must retain exactly one vertex each. On a full half-turn only one
orientation of an edge should be feasible. The two highest selected
Fourier coefficients must be independent of the edge.

With $\theta$ a phase, primes denoting derivatives in $\theta$, put
\begin{equation}\label{eq:data}
 \begin{aligned}
 U&=(1+\cos\theta)/2,& V&=1-U,\\
 B_j&=(U^{H+j})',& \widetilde B_j&=(V^{H+j})'
                   \qquad(1\le j\le k).
 \end{aligned}
\end{equation}
Write $\mathcal B=(B_1,\ldots,B_k,\widetilde B_1,\ldots,
\widetilde B_k)$ as a row. To distinguish the two orientations use
\begin{equation}\label{eq:pulse}
 \begin{aligned}
 O&=\sin^{2m+1}\theta,&
 E&=E_0(\sin^2\theta),\\
 E_0(X)&=X^m\sum_{j=0}^m\binom{1/2}{j}(X-1)^j,&
 g_\pm&=E'\mp O'.
 \end{aligned}
\end{equation}
The shift $\theta\mapsto\theta+\pi$ exchanges the data groups in
\eqref{eq:data} and interchanges $g_+,g_-$ in \eqref{eq:pulse}. For an ordered pair of vertices write
$\zeta=(a\tp,b\tp)\tp$ in the data expressions. The scalar
functions used on a half-turn will be
\begin{equation}\label{eq:f}
 f_\pm(\theta,\zeta)=\epsilon+\sigma g_\pm(\theta)
                         +\eta\mathcal B(\theta)\zeta .
\end{equation}
All terms after $\epsilon$ are derivatives of periodic functions.
The data frequencies are at most $H+k$ in absolute value and
those of $O'$ are at most $2m+1$. In $E'$, the frequencies $N$ and
$N-2$ are both present and $N-1$ is absent. Indeed the last summand
of $E$ is a nonzero multiple of
$4^{-m}\sin^{2m}(2\theta)$, with highest frequency $4m$ and only
multiples of four. The penultimate summand has degree $4m-2$ in
sines and cosines with nonzero top coefficient, and all earlier
terms have lower degree. Thus the coefficients required in
Lemma~\ref{lem:fourier}(2) come solely from $\sigma E'$.

We choose the rational constants so that the phase determines the
orientation on every complete half-turn. Recall that $\ell$ and
the operators in \eqref{eq:jet} depend on $m$.

\begin{lemma}\label{lem:size}
One can effectively choose $m$ and positive rationals
$\epsilon,\sigma,\eta$ such that for every real
$\zeta\in[-1,1]^{2k}$, on $0\le\theta\le\pi$ for $f_+$ and
$\pi\le\theta\le2\pi$ for $f_-$,
\begin{equation}\label{eq:bounds}
 \norm{\cP f}_2<1/4,\qquad
 0<\frac{\cL f}{\sqrt{1-\norm{\cP f}_2^2}}<1/2.
\end{equation}
For the opposite choice on either half-turn there is an interior
point where $\abs f>\norm\ell_2$.
\end{lemma}

\begin{proof}
Use
\[
 \epsilon=\frac1{64(1+\norm{\cP 1}_1+\mu_0)},\quad
 \sigma=4(1+\norm\ell_1),\quad g_0=\epsilon\mu_0>0 .
\]
Here $\mu_0=\prod_\nu\omega_\nu^2$ and we use the vector norm
$\norm\ell_1=\sum_{j=1}^d\abs{\ell_j}\ge\norm\ell_2$.
We first bound
$\sigma g_+$ on the upper half-turn, including derivatives.
On $0\le y\le1$ the polynomial $R(y)=E_0(y^2)-y^{2m+1}$ satisfies
\begin{equation}\label{eq:approx}
 \abs{R(y)}\le y^{2m}(1-y^2)^{m+1}\le4^{-m}.
\end{equation}
Indeed the terms of the binomial series for $\sqrt{1-x}$ after
the constant have negative coefficients with absolute sum one,
by monotone convergence as $x$ increases to one. Substitute
$x=1-y^2$ and bound the tail.

For a polynomial of degree at most $N$ on $[0,1]$, differentiation
costs at most $4N^3$ in sup norm. To see this, expand in the
polynomials $T_j(2y-1)$ defined by $T_j(\cos t)=\cos(jt)$.
Cosine orthogonality bounds the coefficients by twice the original
sup norm. Also $\norm{T_j'}_\infty\le j^2$ on $[-1,1]$ from
$\abs{\sin(jt)}\le j\abs{\sin t}$. Summation gives the bound.
Iterate it on $R$ starting from \eqref{eq:approx}. In differentiating $R(\sin\theta)$ at step
$j+1$, each term has at most $j$ inner derivative factors and
one outer derivative to differentiate. Hence for all derivatives
through order $d$ of $g_+=(R(\sin\theta))'$ the bound is
\begin{equation}\label{eq:choose}
 (d+1)!\,(4N^3)^{d+1}4^{-m}.
\end{equation}
Increase $m$ until \eqref{eq:choose} times $\sigma$ and the sum
of the absolute coefficients of all operators in $\cP,\cL$ is
less than $g_0/8$. This terminates. With $d$ fixed, the coefficients
obtained by inversion in \eqref{eq:jet} and in the definition of
$\ell$ are rational functions of $m$ with no poles here. Each nonzero rational function has eventually constant sign,
so the absolute coefficient sums and $1/g_0$ grow at most
polynomially. Translation gives the same
bound for $g_-$ on the lower half-turn.

Next take $\eta>0$ rational small enough for the same bound $g_0/8$
on the data contribution to both $\norm{\cP f}_1$ and $\abs{\cL f}$
on the whole circle. For instance the sums of absolute Fourier
coefficients of $U,V$ are one, so for their powers in
\eqref{eq:data} the derivative bounds through order $d+1$ are
at most $(H+k)^{d+1}$. It suffices to multiply this by $2k\eta$
and the same operator coefficient sum. Now
$\norm{\cP f}_2\le 1/64+g_0/4$ and
$3g_0/4\le\cL f\le5g_0/4$, with $g_0\le1/64$.
This proves \eqref{eq:bounds}.

At $\cos\theta=1/\sqrt{2m+1}$ in the upper half-turn,
\[
 \abs{O'}=\sqrt{2m+1}\,(1-1/(2m+1))^m
          \ge \sqrt{2m+1}/2>1
\]
by the binomial inequality. There $f_-=f_++2\sigma O'$, so
$\abs{f_-}\ge2\sigma-\norm\ell_2/4>\norm\ell_2$ by
\eqref{eq:bounds} and $\ell\cP f_+=f_+$. The other half-turn
follows by translation and exchange of the two groups.
\end{proof}

\subsection{Recovery of the vertex coordinates}
We need ranks at the ends of the half-turns, in their interiors,
and for complex phases. A finite complex phase means
$c^2+w^2=1$ with $c,w\in\C$. Locally one may take
$c=\cos\theta,w=\sin\theta$ by a logarithm of $c+\ii w\ne0$.
Define
\begin{equation}\label{eq:M}
 M=\eta[\cP B_1,\ldots,\cP B_k,\cP\widetilde B_1,\ldots,
             \cP\widetilde B_k],\qquad
 G_\pm=\cP(\epsilon+\sigma g_\pm).
\end{equation}
Thus $P=G_\pm+M\zeta$ on the proposed arc.
By the first $d-1$ row coordinates we mean $\ell A^j$ for
$0\le j\le d-2$.

\begin{lemma}\label{lem:ranks}
The following ranks hold for the functions in \eqref{eq:M}.
\begin{enumerate}
\item At $\theta=0$ the first $k$ columns of $M$ are independent
and the last $k$ are zero. At $\theta=\pi$ the groups exchange roles.
At both endpoints $G_+=G_-=\epsilon\cP 1$.
\item At every finite complex phase with $w\ne0$ the columns of
$[M,\cP O']$ are independent already in the first $d-1$ row
coordinates.
\item The Fourier coefficient matrix of the $2k$ scalar functions
in $\mathcal B$, restricted to positive frequencies, has rank
$2k$. The same holds for negative frequencies.
\end{enumerate}
\end{lemma}

\begin{proof}
\parthead{1}
At zero the vanishing assertions follow from the powers of $V$
and $\sin\theta$. A nonzero combination of the $B_j$ has the form
$U' U^H Q(U)$ with $Q$ a nonzero polynomial of degree at most $k-1$.
Since $U'$ has order one and $U-1$ order two, the vanishing order is
at most $2k-1<d$. This proves independence by \eqref{eq:jet}.
Translation gives the result at $\pi$.

\parthead{2}
Divide the data functions and $O'$ by $U'\ne0$ and take the local
parameter $X=U\ne0,1$. Up to nonzero constants, the data functions
are then the polynomial entries of the list of $r=2k+2$ functions
\begin{equation}\label{eq:wrons}
 \begin{gathered}
 X^{H+j-1},\quad(1-X)^{H+j-1}\quad (1\le j\le k),\\
 Y=X^{m-1/2}(1-X)^{m-1/2},\qquad XY.
 \end{gathered}
\end{equation}
The remaining function $O'/U'$ is a nonzero constant times
$(2X-1)Y$ for a local square root. The polynomial group is
independent. At $X=0$ the first group vanishes to order at least
$H$, whereas a nonzero combination of $(1-X)^{H+j-1}$ has order
at most $k-1$. A nonzero $(a+bX)Y$ cannot be a polynomial, since
its square has odd vanishing order at zero. Thus the functions
in \eqref{eq:wrons} are independent on every such disk.

Their Wronskian is not identically zero. Indeed by constant column
operations on the Taylor series one obtains functions with distinct
vanishing orders, and the lowest coefficient in the determinant
is a nonzero multiple of the Vandermonde determinant of these orders
in the falling factorial basis. For a function $X^a(1-X)^b$ in
\eqref{eq:wrons}, its $j$th derivative divided by itself and
multiplied by $[X(1-X)]^j$ is a polynomial of degree at most $j$
by induction. After these column and row factors are removed, the
Wronskian is a nonzero polynomial of degree at most $r(r-1)/2$.
The removed factors are units on the disk. If a nontrivial
combination has order $u\ge r-1$, use it as one column in an
invertible change of basis. The Wronskian then has order at least
$u-r+1$. Consequently $u\le r(r-1)/2+r-1<d-1$ by
\eqref{eq:d}. This order bound
is preserved under the local change of parameter and multiplication
by $U'$. The jet through order $d-2$ therefore detects every
nonzero combination.

\parthead{3}
All $2k$ data functions are odd in $\theta$. In any combination,
vanishing of the positive coefficients gives vanishing of all the
negative ones and conversely. The constant coefficient is zero.
Independence in (2) proves the two ranks.
\end{proof}

%% file: sections/motions.tex
\section{Polynomial constraints and uniqueness for a fixed input}\label{sec:motions}
The functions in \eqref{eq:f} use two vertices as constant
coefficients. We must impose their existence using only the current
state of \eqref{eq:chain}. We first express membership in a column space
by minors. The differential equation will then imply constancy of the
coefficients. To pass to linear equations on tensors we need control of
all complex projective solutions and their first variations.

\subsection{Equations in the two factors}
A polynomial in $(x,q)$ is bihomogeneous if it is homogeneous in each
factor separately. Fix any time in the interval as initial time.
A projective solution is a solution of \eqref{eq:chain} with
nonzero complex initial vector in each factor,
satisfying the given bihomogeneous equations at every time, modulo
independent nonzero constant rescalings of the two factors. We call it
\emph{simple} if every variation of the initial vectors satisfying the
linearized equations at all times for the same input consists only of
the two scalar variations. All linear evolutions here are invertible.

\begin{construction}\label{con:eq}
For \eqref{eq:F} impose
\begin{equation}\label{eq:quadrics}
 c^2+w^2=\tau^2,\qquad P\tp P+z^2=h^2 .
\end{equation}
In the chart $\tau=1$ use the union of two systems, one per sign.
For each sign take the equations
\begin{equation}\label{eq:wedge}
 (P-hG_\pm)\wedge M=0,\qquad P\wedge G_\pm\wedge M=0 .
\end{equation}
Here the wedge denotes all maximal minors with the listed vectors
and all columns of $M$ in order. The second equation will be used
at $\tau=0$.

For every choice of $2k$ rows let $\delta$ be the corresponding
minor of $M$. Write $N_\pm$ for the vector of Cramer numerators with
right side $P-hG_\pm$ on these rows. Denote by $S_+$ the identity
on the two groups of $k$ entries and by $S_-$ their exchange. For each
component $F_j$ of degree $e_j$ take also the equation
\begin{equation}\label{eq:cramer}
 (h\delta)^{e_j} F_j\big(S_\pm N_\pm/(h\delta)\big)=0,
\end{equation}
expanded as a polynomial. Constant equations are read literally.
All these equations are homogeneous in $x$.

For homogeneity in $q$, first expand each expression on the circle
into powers of $Z_0=c+\ii w$ with $Z_0^{-1}=c-\ii w$. A Laurent
term of exponent $j$ is represented by
\[
 \tau^{D-\abs j}
 \begin{cases}
 (c+\ii w)^j & j\ge0,\\
 (c-\ii w)^{-j} & j<0 ,
 \end{cases}
\]
where $D$ is the largest absolute exponent. For each of the two
wedges in \eqref{eq:wedge} expand the \emph{whole wedge} first
and take a common $D$ over its components. Discard identically zero
expressions. The resulting coefficients are rational and real by
conjugate symmetry. Finally take all products of an equation for
one sign and an equation for the other sign, in addition to the two
equations \eqref{eq:quadrics}.
\end{construction}

These products vanish exactly on the union. At a finite phase
$w\ne0$ after normalization $\tau=1$, the columns of $M$ have full
rank. If $h=1$, the equations for a sign then say exactly
\begin{equation}\label{eq:member}
 P=G_\pm+M\zeta,\qquad F(S_\pm\zeta)=0.
\end{equation}
Indeed some $\delta\ne0$ recovers $\zeta$ in \eqref{eq:cramer}.
Conversely column membership gives $N_\pm=\delta\zeta$ for every
choice of rows, even when the minor vanishes. At $h=0$ we will need
only the implication $P\in\op{im}M$.

\subsection{Projective points with a vanishing constant coordinate}
A real trajectory satisfying \eqref{eq:quadrics} cannot have a
vanishing constant coordinate unless the corresponding factor is
zero. Over $\C$ the two quadrics allow isotropic vectors. We exclude
them using the dynamics.

\begin{lemma}\label{lem:infty}
Every projective solution of Construction~\ref{con:eq} on a positive
interval satisfies $\tau h\ne0$.
\end{lemma}

\begin{proof}
\step{Case 1. $\tau=0$}
Exactly one of $c+\ii w,c-\ii w$ is nonzero. It remains nonzero
throughout by \eqref{eq:chain}. Suppose first $c+\ii w\ne0$.
By Lemma~\ref{lem:ranks}(3), constant invertible complex column
operations on the scalar data functions give distinct highest positive
frequencies $\nu_1,\ldots,\nu_{2k}$, all at most $H+k$.
Indeed one can eliminate in descending order of positive frequency.
The corresponding columns of $M$ have leading vectors proportional
to $V_{\nu_i}$. Each $G_\pm$ has leading vector proportional to
$V_N$. In the first $d-1$ row coordinates these vectors are
independent, since \eqref{eq:jet} gives the columns
$((\ii\nu)^j)_{0\le j\le d-2}$ at distinct frequencies.

Column operations multiply the wedge by a nonzero scalar. Thus
$G_\pm\wedge M$ has highest exponent $N+\sum_i\nu_i$, and
the wedge of $M$ alone has highest exponent $\sum_i\nu_i$.
The negative extremes are their opposites by reality before column
operations. The top coefficients of $P\wedge G_\pm\wedge M$ are
nonzero as a vector of linear forms in the free column $P$, since
$d>2k+1$. With the degrees chosen in Construction~\ref{con:eq},
only the top positive terms remain at $\tau=0$. Therefore the first
wedge in \eqref{eq:wedge} gives $h=0$ and the second gives
\begin{equation}\label{eq:infspan}
 P\in\Span_\C\{V_{\nu_1},\ldots,V_{\nu_{2k}},V_N\}.
\end{equation}
This holds for both signs, at every time.

Write $P=\sum_\nu b_\nu(t)V_\nu$ over the frequencies in
\eqref{eq:infspan}. The
coefficients are absolutely continuous on compact subintervals.
In the first $d-1$ row coordinates \eqref{eq:chain} now gives
\[
 \sum_\nu(\dot b_\nu-\ii\nu b_\nu)(\ii\nu)^j=0
                 \qquad(0\le j\le d-2)
\]
almost everywhere, so each $b_\nu$ is a constant times
$\ee^{\ii\nu t}$. The function $\ell P=\sum_\nu b_\nu$ cannot vanish
identically, since then $P=0$ and $z=0$ by \eqref{eq:quadrics},
contradicting $x\ne0$. The resulting positive-only sum contradicts
Lemma~\ref{lem:fourier}(1). When $c-\ii w\ne0$ the conjugate
solution is in the case just excluded.

\step{Case 2. $\tau\ne0$, $h=0$}
Normalize $\tau=1$ and write $c+\ii w=\chi\ee^{\ii t}$ with
$\chi\in\C\setminus\{0\}$. Choose a nonempty open subinterval
where $w\ne0$. We have $P=M\zeta$ there, with $\zeta$ locally
absolutely continuous by any locally invertible row minor.
For constant coefficients every column in \eqref{eq:M} satisfies
the first $d-1$ equations in the row coordinates of $P$, since
the phase derivative is the time derivative. Comparing with the
equations for $P$ gives
\begin{equation}\label{eq:const}
 \ell A^j M\dot\zeta=0\quad(0\le j\le d-2)
 \quad\text{almost everywhere}.
\end{equation}
Thus $\zeta$ is constant by Lemma~\ref{lem:ranks}(2).
The function $\ell P$ is a Fourier polynomial with zero constant
term. It cannot be identically zero by \eqref{eq:P} and
\eqref{eq:quadrics}. By Lemma~\ref{lem:fourier}(1) the pair
$(P,z)$ is real up to a single scalar. Its bilinear energy cannot
be zero, contrary to $h=0$.
\end{proof}

\subsection{The only ambiguity is a half-turn}
For $h=\tau=1$ the two signs in \eqref{eq:member} give disjoint
column conditions where $w\ne0$. Indeed their difference would
express $2\sigma\cP O'$ in the span of $M$, contrary to
Lemma~\ref{lem:ranks}(2). Each sign holds on a relatively closed
set, so the sign is constant on a connected interval avoiding
$w=0$. As in \eqref{eq:const}, the data $\zeta$ are constant there.

\begin{proposition}\label{prop:simple}
For each input and interval, Construction~\ref{con:eq} has either
no projective solution or exactly two simple ones. In the latter
case after normalization $h=\tau=1$ the solutions are real, have
the same $P,z$, and are exchanged by
\begin{equation}\label{eq:invol}
 (x,\tau,c,w)\longmapsto (x,\tau,-c,-w).
\end{equation}
The input is nonzero almost everywhere and cannot be essentially
countably valued on any subinterval.
\end{proposition}

\begin{proof}
We first compare the normalized solutions and then repeat the
frequency comparison for their linearized equations.

\step{Step 1. Comparison and reality}
For two solutions take an open interval avoiding the isolated zeros
of both $w$ coordinates. Lemma~\ref{lem:infty} permits normalization.
Write $c+\ii w=\chi\ee^{\ii t}$ for either solution. In the Fourier
polynomial $f=\ell P$ of \eqref{eq:f} the coefficients at $N,N-2$
are fixed nonzero numbers times $\chi^N,\chi^{N-2}$, respectively.
They come from the same term $\sigma E'$ for both signs.
Lemma~\ref{lem:fourier}(2) shows that $\chi^2$ agrees for the two
solutions. Both $N$ and $-N$ are even, so the coefficients at
both extreme frequencies agree. The constant coefficients are both
$\epsilon$.

Since the two solutions have the same input $v$, their difference
$(\Delta P,\Delta z)$ solves the linear equations for $P,z$ in
\eqref{eq:chain}. Its observation $\Delta f=\ell\Delta P$ has
zero constant term and only frequencies of modulus less than $N$.
If $\Delta f\ne0$, Lemma~\ref{lem:fourier}(1) gives a highest
frequency $j$ with $0<j<N$. The rational function
\eqref{eq:rational} for this difference would then have value
$D_j$ at infinity. Yet it represents the same $v^2$ and must
coincide with the original rational function, whose value there
is $D_N\ne D_j$. Hence $\Delta f=0$. Equations \eqref{eq:P}
and $v\ne0$ almost everywhere give equality of $P,z$ on the
subinterval, and linear uniqueness gives equality throughout.

The conjugate solution has phase constant $1/\bar\chi$. Comparison
gives real $P,z$ and $\chi^2=(1/\bar\chi)^2$, whence $\abs\chi=1$.
Thus the clock and the uniquely determined data are real. On every
interval avoiding $w=0$, \eqref{eq:member} now gives a genuine
bounded edge. The involution \eqref{eq:invol} exchanges the signs
and swaps the data groups. Hence the other solution always exists,
also at the isolated zeros of $w$ by continuity. It is distinct
after normalization. By \eqref{eq:second}, $\mathcal U$ is
nonconstant on each such interval. Each of its level sets on a
bounded arc is finite away from poles, so $v^2$ cannot take only
countably many values almost everywhere on any subinterval.
Nonvanishing of $v,z$ almost everywhere follows from
Lemma~\ref{lem:fourier}.

\step{Step 2. Simplicity}
Subtract scalar variations to arrange $\delta h=\delta\tau=0$.
The linearized circle equation and the clock dynamics give
$(\delta c,\delta w)=(-w,c)\delta\theta$ for a complex constant
$\delta\theta$. Work on an open subinterval with $w\ne0$ and a
fixed nonzero minor of $M$. At each point some equation of the
other sign is nonzero. The linearizations of the products in
Construction~\ref{con:eq} therefore imply the linearizations of
the active equations. Solving for the data on the chosen row
minor and differentiating the column membership gives
\begin{equation}\label{eq:var}
 \delta P=(G_\pm'+M'\zeta)\delta\theta+M\delta\zeta .
\end{equation}
More explicitly, the chosen rows define $\delta\zeta$ uniquely.
On every remaining row the residual times the chosen nonzero minor
is, up to sign, the linearized enlarged minor in the first wedge of
\eqref{eq:wedge}. This gives \eqref{eq:var} on all rows.
The phase derivatives themselves satisfy the first $d-1$ equations
in row coordinates. As \eqref{eq:const} holds also with
$\delta\zeta$ in place of $\zeta$, the variation of the data is
constant.

Now $\delta f=\ell\delta P$ has zero constant term. If
$\delta\theta\ne0$, its two coefficients at $N,j=N-2$ are
$\ii N F_N\delta\theta$ and $\ii j F_j\delta\theta$, with the
coefficient at $N-1$ zero. Their ratio differs by a factor $j/N$
from the required ratio in \eqref{eq:second}. This contradicts
the fact that $(\delta P,\delta z)$ evolves with the very same input.
Thus $\delta\theta=0$. Any nonzero $\delta f$ now has smaller
frequencies and is excluded as in Step~1. Then $\delta P=\delta z=0$,
first on the subinterval and then everywhere. This proves simplicity
even for singular edge equations $F$.
\end{proof}

\subsection{Paths, contacts and periods}\label{sec:cycles}
Consider a nonzero normalized projective motion. Its real phase is
$\theta=t+\phi$. We call $\theta\in\pi\Z$ a contact. On each open
arc between contacts, including partial arcs, the data satisfy
\eqref{eq:member}. At a contact with $\theta=0\bmod 2\pi$, the
only data retained by $P$ are the first $k$ coordinates $a$ of
$\zeta$, and they are determined uniquely by $P$, by
Lemma~\ref{lem:ranks}(1). At $\pi\bmod 2\pi$ the last $k$
coordinates $b$ are retained. The two incident arcs therefore agree
on the vertex retained at a contact. Since the stored parameters of
the two ends of every edge agree, $\rho$ is constant throughout,
even on a short interval. It is also unchanged under
\eqref{eq:invol}.

On a complete upper half-turn the sign must be plus, since the other
choice would give $\abs{\ell P}>\norm\ell_2$ somewhere by
Lemma~\ref{lem:size}, contradicting \eqref{eq:quadrics}. On a
complete lower half-turn the sign is minus. Hence the successive
edges point from $a$ to $b$ on upper half-turns and from $b$ to $a$
on lower ones. Starting at the first contact on the half-line gives
an infinite path, whatever the initial phase.
Figure~\ref{fig:transfer} shows the order of the two groups over
three consecutive edges, starting at phase zero. At phase $\pi$
the first group can change because the first $k$ columns of $M$
vanish there. At phase $2\pi$ only the second group can change.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth,x=3.45cm,y=0.8cm]
\draw[->,semithick] (-.08,0)--(3.18,0) node[right] {$\theta$};
\foreach \j/\anglevalue in {0/0,1/\pi,2/2\pi,3/3\pi}{
 \draw (\j,.12)--(\j,-.12) node[below] {$\anglevalue$};
 \draw[gray,dotted] (\j,-.77)--(\j,-2.9);
}
\foreach \j/\s in {0/+,1/-,2/+}{
 \node at (\j+.5,.46) {$f_{\s}$};
}
\node[anchor=east] at (-.06,-1.28) {first group};
\node[anchor=east] at (-.06,-2.43) {second group};
\foreach \j/\a/\b in {0/0/1,1/2/1,2/2/3}{
 \node (a\j) at (\j+.5,-1.28) {$a_{\a}$};
 \node (b\j) at (\j+.5,-2.43) {$a_{\b}$};
}
\draw[semithick,->] (a0)--(b0);
\draw[semithick,->] (b1)--(a1);
\draw[semithick,->] (a2)--(b2);
\draw[semithick,->] (b0)--(b1);
\draw[semithick,->] (a1)--(a2);
\end{tikzpicture}
\caption{Vertical arrows give the edges. Horizontal arrows carry the shared vertex.}
\label{fig:transfer}
\end{figure}

Conversely, start at phase zero with $h=\tau=1$. On each successive
half-turn take the next edge of an infinite path, placing the source
in the first group for upper half-turns and in the second for lower
ones. With the indicated sign in \eqref{eq:f}, define
\begin{equation}\label{eq:real}
 P=\cP f,\qquad z=\sqrt{1-P\tp P},\qquad v=\cL f/z .
\end{equation}
Lemma~\ref{lem:size} and \eqref{eq:P} give the equations and
admissible input on each open arc. At contacts the columns match by
Lemma~\ref{lem:ranks}(1), and $z$ also matches since it is positive.
The concatenated motion is locally absolutely continuous. The
polynomial equations hold at contacts by continuity.

If $v$ has period $t_0$, translating a half-line solution by
$t_0$ gives another solution for the same input. By
Proposition~\ref{prop:simple} the normalized $P,z$ agree and the
phase changes by $0$ or $\pi$ modulo $2\pi$. Thus $t_0=l\pi$ with
$l\ge1$. The vertex read at a contact agrees with the one $l$
contacts later. Indeed the phase exchange interchanges the two
data groups and leaves the vertex represented at the endpoint
unchanged. This gives a cycle of length $l$. Conversely, repeating
a cycle gives an input of period $l\pi$ in \eqref{eq:real}. For even $l$ the phase and both groups repeat after the cycle.
For odd $l$ the group order is reversed and the sign changes.
Using the exchange $S_-$ of Construction~\ref{con:eq}, we have
\[
 f_-(\theta+\pi,S_-\zeta)=f_+(\theta,\zeta),\qquad
 f_+(\theta+\pi,S_-\zeta)=f_-(\theta,\zeta).
\]
Thus $f$ and its derivatives, hence also the quotient in
\eqref{eq:real}, repeat on the open arcs in either case.

%% file: sections/tensors.tex
\section{From projective motions to linear outputs}\label{sec:tensors}
The polynomial constraints now describe the right motions. A tensor
power represents monomials linearly, but a general vector in the
tensor space need not come from a point. We show that the linear
equations holding throughout a time interval admit only the span
of the desired powers. The degree has to be chosen uniformly before
the input and the length of the interval are known.

\subsection{A uniform degree}
Let $S=\C[X_1,\ldots,X_n]$ with homogeneous parts $S_j$.
For a homogeneous ideal $I_0$ write $(I_0)_j=I_0\cap S_j$.
A projective zero is simple if the linearizations of the defining
forms at a nonzero representative have common kernel just the
radial line. This criterion is unchanged on replacing generators
by any other generating family, by the product rule.

\begin{lemma}\label{lem:degree}
There is an effectively computable $D(n,b)$ with the following
property. Let $I_0$ be generated by any collection of homogeneous
forms of degrees at most $b$. Suppose its projective zeros consist
of $k\le2$ simple points, allowing $k=0$. For every $j\ge D(n,b)$,
the annihilator of $(I_0)_j$ in $S_j^*$ is spanned by evaluations
at representatives of those points.
\end{lemma}

\begin{proof}
We give the algebraic ingredients first, to specify the effectivity
needed here. We then prove the assertion for each ideal and bound the
degree uniformly.

\step{Step 1. Finiteness and elimination}
In a polynomial ring over a field every ideal has a finite generating
set. For completeness choose a graded lexicographic monomial order.
The leading monomials in the ideal are closed under taking multiples
and have finitely many minimal elements under divisibility. Indeed
from any infinite sequence of exponent vectors one can successively
extract an infinite nondecreasing subsequence in each coordinate,
excluding an infinite antichain. Choose a polynomial for each minimal
monomial. Repeated leading-term subtraction, which terminates by
the well-order, expresses every member in these polynomials.
In particular ascending chains of ideals stabilize by applying finite
generation to their union.

We also recall an elimination argument over $\C$. To eliminate one
existential variable $y$, write the condition as a disjunction of
conjunctions of polynomial equations and inequations. In one
conjunction take the product $Q$ of the polynomials required to be
nonzero. Branch on leading coefficients to determine the degrees in
$y$, including identically zero cases. If all equations are identically
zero, only $Q\not\equiv0$ is required, since the field is infinite.
Otherwise compute the monic greatest common divisor $g$ of the
nonzero equations in $y$ by Euclidean division, again branching
on coefficients and clearing denominators on each branch.
A suitable root exists precisely if
\[
 l=\deg g>0\quad\text{and}\quad g\nmid Q^l .
\]
Indeed if every root of $g$ is a root of $Q$, the power $l$ covers
all multiplicities. These tests involve only polynomial equalities
and inequalities of the form $\ne0$ in the remaining variables.
There are finitely many branches since degrees drop. Iteration and
negation decide quantified polynomial sentences over $\C$ with
rational coefficients.

The same calculation proves the form of the Nullstellensatz we need.
A complex polynomial system with a solution in any field extension
has a solution in $\C$. At each elimination step the tests just
described are necessary over the extension, and sufficient over
$\C$, so the assertion follows by induction on the number of
variables. A proper ideal lies in a maximal ideal by the chain
condition. The images of the variables in the quotient field give
a common zero over an extension, hence a complex zero. If a
polynomial $f$ vanishes at all zeros of an ideal $J$, adjoining
$1-yf$ gives the unit ideal in the enlarged ring. For $f\ne0$,
substitute $y=1/f$ in a representation of $1$ and clear denominators.
Thus some positive power of $f$ lies in $J$. The assertion is
immediate for $f=0$ as well.

\step{Step 2. One ideal}
In each generator degree take a basis of the span of the given
forms, so even an infinite family reduces to finitely many forms.
If $k=0$, every variable vanishes on the affine zero set. Some
power of each belongs to $I_0$ by Step~1. All sufficiently large
monomials are then in $I_0$.

For $k>0$, choose a linear form $L$ nonzero at every point and
dehomogenize in the chart $L=1$. Let $J$ be the resulting ideal
and $\mathfrak m_i$ the maximal ideals of the points there.
By Step~1 the radical of $J$ is $\bigcap_i\mathfrak m_i$.
A power of this intersection lies in $J$, since it has finitely
many generators each with a power in $J$. Simplicity means that
the linear terms at each point span all linear terms in the chart.
Thus $\mathfrak m_i\subset J+\mathfrak m_i^2$ and, iterating
modulo $J$, $\mathfrak m_i\subset J+\mathfrak m_i^a$ for every
$a\ge1$. For sufficiently large $a$ we obtain
\[
 \prod_i\mathfrak m_i\ \subset\
 J+\prod_i\mathfrak m_i^a=J.
\]
Distinct point ideals are comaximal, as witnessed by a linear
function separating the points. Hence $J=\bigcap_i\mathfrak m_i$.

There are no projective zeros after adjoining $L$ to $I_0$.
By the empty case, multiplication by $L$ on $S/I_0$ is surjective
from one grade to the next in all sufficiently high degrees.
The dimensions then stabilize and multiplication is also injective.
Any homogeneous form in these degrees vanishing at the points
dehomogenizes into $J$. Homogenizing an expression in its generators
after raising all terms to a common degree shows that some power
of $L$ times the form belongs to $I_0$. By injectivity the form
itself belongs to $I_0$. Evaluations are independent in every
positive grade, using powers of separating linear forms when $k=2$.
This proves the assertion for a fixed ideal.

\step{Step 3. A common effective grade}
Pad the generators in each degree $i\le b$ by zeros to $\dim S_i$
forms. In the finite affine space of their coefficients the condition
\begin{equation}\label{eq:rankgrade}
 \dim\big(S_j/(I_0)_j\big)\le k
\end{equation}
is Zariski open. It is a rank lower bound on the matrix with all
monomial multiples of the generators of degree $j$ as its rows.
For each $k=0,1,2$ these open sets increase for $j\ge2$.
To verify this, call a monomial missing if it is not the leading
monomial of a form in the corresponding ideal component.
Row reduction shows that the missing monomials count the quotient
dimension. Each degree-$j$ divisor of a missing monomial at degree
$j+1$ is missing, since a leading monomial can be multiplied.

With at most one missing monomial only a pure power can follow,
and at most one. With two missing monomials a non-pure successor
must have both as its distinct degree-$j$ divisors and is their
least common multiple. There is at most one such successor.
If both predecessors are pure powers, their least common multiple
has degree $2j>j+1$, so only pure powers can follow. Otherwise
there is at most one pure successor. This proves the increase.

By Step~1 descending chains of algebraic sets stabilize, by
considering their vanishing ideals. Thus the open sets stabilize.
By Step~2 every qualifying system satisfies \eqref{eq:rankgrade}
at a common finite grade. To find one, enumerate $j\ge\max(2,b)$
and test for each $k$ whether exactly $k$ distinct simple projective
zeros implies \eqref{eq:rankgrade} for every coefficient tuple.
Nonzero representatives, proportionality, exhaustiveness of the
list of representatives and the linearized ranks are all quantified
polynomial conditions. Step~1 decides each test, and stabilization
proves termination. Independence of evaluations gives equality
of dimensions for the qualifying tuples and the asserted span.
\end{proof}

\subsection{The linear system}
We now give the matrices of \eqref{eq:scalar} as finite operations
on those of \eqref{eq:chain}. Pulling equations back along a flow
will be used only to prove the construction works.

Let $\mathcal X,\mathcal Q$ be the real coordinate spaces of $x,q$
and $W=\mathcal X\otimes\mathcal Q$. A vector $w_0\in W$ is a
rectangular array. Impose all its two-by-two minors. A nonzero
solution has the form $x\otimes q$. In a chart where entry $(i,j)$
is nonzero, entry $(a,b)$ must equal
$(w_0)_{aj}(w_0)_{ib}/(w_0)_{ij}$. Thus the two factors are determined
up to reciprocal scaling. Differentiating these same formulas shows
that every variation satisfying the linearized minors has the form
$\delta x\otimes q+x\otimes\delta q$, with the corresponding
scalar ambiguity.

Equalize the degrees of each bihomogeneous equation of
Construction~\ref{con:eq} by multiplying it by every monomial of
the degree difference in the smaller-degree factor. On nonzero
factors some such multiplier is nonzero. Consequently this operation
preserves both zeros and the linearized conditions at the zeros.
Pairing the $x$ and $q$ entries in each monomial of bidegree $(j,j)$
gives a homogeneous polynomial of degree $j$ on $W$. Together with
the minors these form a finite list of rational homogeneous polynomials
$\mathcal H$. Different pairings agree at every $x\otimes q$.
Differentiating this identity in the factors gives equal first
variations in every direction $\delta x\otimes q+x\otimes\delta q$.
These are precisely the directions allowed by the linearized minors
at a rank-one array.

Denote the generators in \eqref{eq:chain} by $A_x(v)$ and $A_q$.
On $W$ use
\[
 B(v)=A_x(v)\otimes\Id+\Id\otimes A_q .
\]
This is skew-symmetric. Its transition $U(t)$ from an initial time
is the tensor product of the two transitions, by the product rule.
For any fixed measurable input and interval, take the homogeneous
ideal
\begin{equation}\label{eq:ideal}
 I_v=\big( H\circ U(t):H\in\mathcal H,\ t\text{ in the interval}\big)
\end{equation}
over $\C$. Its projective zeros are exactly the projective motions
of Construction~\ref{con:eq} at the initial time, under the tensor
identification. Its linearizations test the corresponding variations
with the same input. By Proposition~\ref{prop:simple} and the minor
calculation there are zero or two simple points. In particular a
variation of the two factors by separate scalars gives only a radial
variation on $W$.

Choose $D$ by Lemma~\ref{lem:degree} with $n=\dim W$ and $b$ the
largest degree in $\mathcal H$, allowing any increase for the
polynomials in the next subsection. On the full tensor space
$W^{\otimes D}$ set
\begin{equation}\label{eq:Ktensor}
 K(v)=\sum_{i=1}^D
 \Id^{\otimes(i-1)}\otimes B(v)\otimes\Id^{\otimes(D-i)} .
\end{equation}
This is still rational, skew-symmetric and affine in $v$.
Impose linear rows for symmetry of $T$ under permutations of
the $D$ factors. On symmetric arrays each degree-$D$ monomial
$X_{i_1}\cdots X_{i_D}$ acts by reading $T_{i_1,\ldots,i_D}$.
This is a nondegenerate pairing with degree-$D$ forms since each
monomial corresponds to exactly one independent component.
Take further linear rows for every degree-$D$ monomial multiple
of each $H\in\mathcal H$.

Choose an initial time in the interval and translate it to zero.
The solution at time $t$ is $U(t)^{\otimes D}T(0)$. Under the pairing, a polynomial row
at $t$ becomes its composition with $U(t)$ at time zero. This follows
on monomials by expanding the tensor product. Symmetry is preserved.
As $U(t)$ is invertible, the transformed multiplier monomials span
every homogeneous multiplier of the same degree. The rows throughout
the interval therefore require exactly that $T(0)$ be symmetric and
annihilate $(I_v)_D$. The rows are fixed, so vanishing almost everywhere
is sufficient by continuity. By Lemma~\ref{lem:degree} the solution
space is spanned over $\C$ by the powers
\begin{equation}\label{eq:powers}
 (x(t)\otimes q(t))^{\otimes D}
\end{equation}
from the projective solutions. This argument also holds on the
half-line, since the generating degrees in \eqref{eq:ideal} do not
change.

Let $R$ on $W$ be induced by \eqref{eq:invol}. This rational
involution commutes with $B(v)$. Include the rows
$T=R^{\otimes D}T$ and call the resulting full output matrix $C$.
When solutions exist the two normalized powers in
\eqref{eq:powers} are real, independent and exchanged by this
involution. The invariant subspace of their span is the line generated by
their sum. Use their
average as normalized vector. The component $h_T$ corresponding
to $(h\tau)^D$ is one on the average. Its row and column in
\eqref{eq:Ktensor} vanish because $h,\tau$ are constant coordinate
axes in skew equations.

\subsection{Linear functions on the normalized motion}
Any rational polynomial in the normalized coordinates $x,q$ can
be represented on \eqref{eq:powers} by a row, provided $D$ is large
enough. Multiply each term by powers of $h,\tau$ to bidegree
$(D,D)$ and use the monomial pairing. On the average of the two
powers the row gives the average of the two polynomial values.
We require only polynomials that agree at the two points.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:scalar}]
\parthead{1}
The preceding construction gives \eqref{eq:scalar} with the stated
one-dimensional bound and distinguished component. Every nonzero
solution comes from the two normalized projective motions, so the
claims on $v$ follow from Proposition~\ref{prop:simple}.

\parthead{2}
The two projective motions have the same stored parameter.
Section~\ref{sec:cycles} gives the path and cycle equivalences. Conversely the average in
\eqref{eq:powers} realizes each motion constructed in \eqref{eq:real}.

\parthead{3}
The coordinates $P,z$ agree on the two powers, as do the real and
imaginary parts of $(c+\ii w)^{L_i}$ because $L_i$ is even.
They yield $P,z,r_i$ by rational rows. Place $d r_i$ in the plane
of $A$ of frequency $L_i$ and zeros elsewhere to define $E_i$.
Then $\dot E_i=AE_i$ and $b_*\tp E_i=(r_i)_1$ by \eqref{eq:A}.

For the remaining rows use the matrix $[M,\cP O']$ and choose a
$(2k+1)$-row minor $\Delta$ nonzero at $\theta=\pi/2$, possible
by Lemma~\ref{lem:ranks}(2). This is a rational test at
$(c,w)=(0,1)$. The minor is a nonzero trigonometric polynomial.
In those rows take Cramer numerators $U_j$ for the first $2k$
unknowns of
\begin{equation}\label{eq:readpar}
 P-\cP(\epsilon+\sigma E')=M\zeta+(\cP O')\gamma .
\end{equation}
On a normalized arc \eqref{eq:readpar} holds with $\gamma=\mp\sigma$.
Thus the polynomials
\begin{equation}\label{eq:delta}
 \Delta^2,\qquad \Delta(U_i+U_{k+i})/2\quad (1\le i\le p)
\end{equation}
give $\Delta^2$ and $\Delta^2\rho_i$, since both data entries
are $\rho_i$. Under a half-turn the first $2k$ columns exchange
groups and the last changes sign, so $\Delta^2$ is unchanged.
The same values are obtained in \eqref{eq:delta} at both points,
also at zeros of $\Delta$ by continuity. The minor is nonzero
almost everywhere. All polynomials used here have known finite
degrees before the tensor space is chosen. Increasing $D$ once to
cover all of them completes the construction.
\end{proof}

Write $d_0,d_i$ for the rows giving \eqref{eq:delta}, respectively.
On a scalar multiple of the normalized solution, every one of these
rows is multiplied by $h_T$, as are the rows for $P,z,r_i,E_i$.
This interpretation allows us to use several copies with different
scales while keeping all the equations linear.

%% file: sections/pairs.tex
\section{Two generators and the parameter entries}\label{sec:pairs}
In Theorem~\ref{thm:scalar} every nonzero motion with zero output
has a constant parameter $\rho$. We now require $\rho=s$.
For the Euclidean metric we add a coupling and its negative
transpose. To vary a single entry we use copies of the same
normalized motion at different scales.

For either construction the listed matrices are the endpoints
$v=0,1/2$. We use the following consequences of
Theorem~\ref{thm:scalar} as criteria for the construction. For each
fixed $s$ and each $v(\cdot)$ we require that nonzero lossless
motions exist precisely when \eqref{eq:scalar} has a nonzero
solution with $\rho=s$. We also require that for this input the
space of lossless initial vectors have dimension at most one.

\subsection{A common Euclidean norm}
Use $K(v)$ of \eqref{eq:Ktensor} and the fixed output array $C$
of \eqref{eq:scalar} in \eqref{eq:damping}, with $D=0$. Append to
the output array the rows
\begin{equation}\label{eq:ranktwo}
 v(d_i-s_i d_0),\qquad 1\le i\le p ,
\end{equation}
including the corresponding negative transpose above. On a nonzero
solution of \eqref{eq:scalar} these rows read
$v h_T\Delta^2(\rho_i-s_i)$. The multiplier is nonzero almost
everywhere by Theorem~\ref{thm:scalar}. Hence the two criteria hold.
Only the second vertex varies, and the change in the output array
is an outer product with the one row $d_0$. The change in the full
matrix is skew of rank at most two. All matrices have symmetric
part $-\Pi$ where $\Pi$ projects onto the damped coordinates.

\subsection{One column and a diagonal metric}
To keep the reverse coupling fixed we arrange that the metric on
the two ends of each coupling has a prescribed ratio. Let
$0<\xi\le1$ be rational and write $\kappa_i=1+\xi s_i$.
We will take $\xi=1$ for the single-entry assertion. The smaller
values will be used for the positive realization.

One group $X$ consists of a tensor $T_X$, a $d$-vector $P_X$ and
a scalar $z_X$. For each $i$ another group $Y_i$ contains two
tensors $T_i,\widehat T_i$, a $d$-vector $P_i$, a scalar $z_i$ and
a two-vector $R_i$. Each tensor obeys $\dot T=K(v)T$ with its own
rows $CT=0$. All copies share the same input. Denote their
distinguished coordinates by $\alpha,\beta_i,\gamma_i$ for
$T_X,T_i,\widehat T_i$, respectively.

The rest of the undamped equations are
\begin{equation}\label{eq:couple}
 \begin{aligned}
 \dot P_X&=AP_X+v b_* z_X,&
 \dot z_X&=-v b_*\tp P_X+v\sum_i(R_i)_1,\\
 \dot P_i&=AP_i+v b_* z_i,&
 \dot z_i&=-v b_*\tp P_i+v(R_i)_1,\\
 \dot R_i&=L_i J R_i-v e_1z_i-\kappa_i v e_1 z_X ,
 \end{aligned}
\end{equation}
where $e_1=(1,0)\tp$. Give every coordinate in $X$ weight one
and every coordinate in $Y_i$ weight $1/\kappa_i$ in a diagonal
quadratic form. The generator in \eqref{eq:couple} is skew-adjoint
in this form. In particular the cross term from $v(R_i)_1$ in
$\dot z_X$ cancels the one from $-\kappa_i v e_1 z_X$ in
$\dot R_i$.

We add fixed output rows within each group. The following notation
specifies \emph{linear} equations. A product of $\alpha$, $\beta_i$
or $\gamma_i$ with a normalized quantity denotes its fixed row on
$T_X$, $T_i$ or $\widehat T_i$, respectively. For example
$\beta_i E_i-\gamma_i P$ means the row array for $E_i$ applied to
$T_i$ minus the row array for $P$ applied to $\widehat T_i$. With
this convention require
\begin{equation}\label{eq:outputcouple}
 \begin{aligned}
  P_X&=\alpha(P+\textstyle\sum_i E_i),& z_X&=\alpha z,\\
  P_i&=\beta_i E_i-\gamma_i P,& z_i&=-\gamma_i z,
       &R_i&=\beta_i r_i,\\
  d_0\widehat T_i&=(d_0+\xi d_i)T_i .
 \end{aligned}
\end{equation}
To form the actual matrices add one damped coordinate of the same
group for each output row. Use the output array and its negative
transpose as in \eqref{eq:damping} and damping $-\Id$. The weights
are constant within each group, so the couplings remain skew-adjoint.
The derivative of the full squared norm is minus twice the squared
norm of the damped coordinates. There are exactly $p$ varying entries,
all at $v=1/2$, in the column $z_X$ and rows $(R_i)_1$.
They are $-\kappa_i/2$.

\begin{lemma}\label{lem:scale}
The system \eqref{eq:couple}--\eqref{eq:outputcouple} with its
tensor equations satisfies both criteria at the start of
Section~\ref{sec:pairs}. On a nonzero lossless motion,
$\alpha=\beta_i\ne0$ and $\gamma_i=\kappa_i\alpha$ for every $i$.
\end{lemma}

\begin{proof}
If all tensors vanish then \eqref{eq:outputcouple} gives zero in
every undamped coordinate. Otherwise, by Theorem~\ref{thm:scalar},
all the nonzero tensors are multiples of the same normalized solution.
The scales $\alpha,\beta_i,\gamma_i$ are constants, possibly zero.
Since $\Delta\ne0$ almost everywhere, the last row of
\eqref{eq:outputcouple} gives
\begin{equation}\label{eq:scale}
 \gamma_i=(1+\xi\rho_i)\beta_i .
\end{equation}
Now compare the derivatives of \eqref{eq:outputcouple} with
\eqref{eq:couple}. The terms $-v\alpha b_*\tp P$ in $\dot z_X$
and $\beta_i L_i J r_i$ in $\dot R_i$ each occur on both sides.
Cancelling them and substituting $b_*\tp E_i=(r_i)_1$ gives
\begin{equation}\label{eq:match}
 v\sum_i(\beta_i-\alpha)\cos L_i\theta=0,\qquad
 v(\gamma_i-\kappa_i\alpha)z=0 .
\end{equation}
Both $v$ and $z$ are nonzero almost everywhere. Distinct positive
frequencies give linearly independent cosines on every interval,
by the Laurent polynomial identity. Thus
$\beta_i=\alpha,\ \gamma_i=\kappa_i\alpha$. The common scale is
nonzero since otherwise all tensors vanish. Comparison with
\eqref{eq:scale} gives $\rho_i=s_i$. The remaining coordinates are
determined linearly by the tensors, so the dimension is at most one.

Conversely take a normalized solution with parameter $s$ and choose
$\alpha=\beta_i=1,\ \gamma_i=\kappa_i$. Use these multiples for
the tensors and define the remaining coordinates by
\eqref{eq:outputcouple}. Equations \eqref{eq:scale} and
\eqref{eq:match} hold. The $P$ equations follow from
$\dot E_i=AE_i$ and \eqref{eq:tools}, while
\[
 -v b_*\tp P_i+v(R_i)_1
 =-v\beta_i(r_i)_1+v\gamma_i b_*\tp P+v\beta_i(r_i)_1
 =-\gamma_i\dot z .
\]
This verifies all equations, including the case of a partial arc.
\end{proof}

\subsection{Periodic tests and strict contraction}
We collect the dynamical consequences for both constructions.
The bound on the dimension of the lossless subspace also controls
areas. For an operator $U$,
write $\bigwedge^2 U$ for its action on alternating two-vectors.
In an inner product the induced operator norm is the product of the
two largest singular values, by a singular value decomposition.

\begin{proposition}\label{prop:dynamics}
In either construction the exponent at $s$ is zero if there is an
infinite path of parameter $s$, and is strictly negative otherwise.
A hull law of period $t_0$ failing exponential decay exists exactly
for $t_0=l\pi$ with a cycle of length $l\ge1$ of parameter $s$.
All countably valued hull laws contract strictly on positive
intervals in the indicated norm. The constant hulls are uniformly
Hurwitz. There exist $C_2,a_2>0$ such that for all parameters held
fixed and all hull transitions,
\begin{equation}\label{eq:area}
 \norm{\textstyle\bigwedge^2\Phi(t,0)}_2\le C_2\ee^{-a_2 t}
 \qquad (t\ge0).
\end{equation}
\end{proposition}

\begin{proof}
The energy identity and Lemma~\ref{lem:contact} give the exponent
test by \eqref{eq:ranktwo} or Lemma~\ref{lem:scale}, together
with Theorem~\ref{thm:scalar}(2). Failure
of periodic decay is equivalent to a nonzero lossless trajectory
for that periodic law, as proved after \eqref{eq:output}. A periodic
matrix law can be represented by periodic values of $v$. Conversely
a periodic input gives a periodic matrix law. This proves the
period assertion including the converse.

A countably valued matrix law has a countably valued representative
$v$ by choosing one representative per value. Preservation of the
norm of any nonzero vector on an interval would give a nonzero
lossless motion, excluded by Theorem~\ref{thm:scalar}(1). Since
operator norms are attained, contraction is strict. In particular
every constant hull matrix has transition norm strictly below one
at time one. This bound is uniform by compactness of $(s,v)$ and
continuity of the matrices and norms, giving a uniform negative
upper bound on spectral abscissae.

For every hull input, preservation of norm on an interval is possible
on a subspace of dimension at most one. In the indicated inner product
all singular values of a transition are at most one, so the second
is strictly less than one. At time one the set of transitions
together with the parameter is compact. Indeed after taking a
convergent subsequence of parameters we can pass to the limit in
the primitive argument of Lemma~\ref{lem:closure}, since the
generators depend uniformly continuously on the parameter.
Consequently the area norms at time one have a common upper bound
strictly less than one.
Multiplying over unit intervals and using uniform equivalence of the
metrics gives \eqref{eq:area}.
\end{proof}

Thus the obstruction at exponent zero can persist when there is
uniform exponential contraction of all areas. The nondecaying listed
trajectory from Lemma~\ref{lem:contact} still loses norm on every
positive interval.

%% file: sections/lie.tex
\section{Full Lie generation with the same two modes}\label{sec:lie}
The tensor representation has many coordinates. We next ensure that
the final dissipative generators have no common proper invariant
subspace, even over $\C$. We change only the damped part and its
couplings. The undamped motions and all the parameter entries just
constructed will remain the same.

\begin{proposition}\label{prop:lie}
Both pairs of Section~\ref{sec:pairs} can be chosen to generate
$\gl_n(\R)$ as a real matrix Lie algebra at every $s\in I^p$,
preserving their conclusions, including Proposition~\ref{prop:dynamics}.
The construction is rational and effective.
\end{proposition}

\begin{proof}
We separate the fixed outputs by rotations on new damped planes.
We then use commutators first within a group and finally between
groups.

\step{Step 1. The fixed rows and the new planes}
Use one group for the Euclidean construction, and the groups $X,Y_i$
for the one-column construction. In group $g$ denote the undamped
space by $U_g$, the rows of the fixed output by $C_g$, and the
undamped skew matrix at $v=0$ by $K_{0g}$. At that vertex there
are no cross couplings between groups and all rows in
\eqref{eq:ranktwo} vanish. We have
\begin{equation}\label{eq:obs}
 \Span\{\text{rows of }C_g K_{0g}^j:j\ge0\}=U_g^*.
\end{equation}
Otherwise the exponential series applied to a nonzero vector in the
common kernel would give a motion with zero output at constant
$v=0$, extending it by zero in all other groups. This contradicts
Proposition~\ref{prop:dynamics}.

In the Euclidean case keep the damped space $E_g$ for the variable
rows \eqref{eq:ranktwo} with their negative transpose. In every
group without such rows introduce one uncoupled damped coordinate
as $E_g$. All dampings here are $-\Id$. We replace the original
damped coordinates for $C_g$ by a space $Z_g$ of at least three
planes. Fix a unit coordinate row $e_g$ on $E_g$. On each plane
use two coupling rows
\[
 e_g,\quad r_j\qquad\text{from }U_g\oplus E_g,
\]
extended by zeros as necessary. Choose the $r_j$ to span
$\op{row}(C_g)\oplus E_g^*$, using small positive rational multiples
of the defining rows and coordinate rows, and zeros for padding.
Require $\norm{r_j}_2\le1/2$. Use the same coupling and its negative
transpose at both vertices. Give $Z_g$ damping $-\Id$, zero skew at
vertex zero and a separate rotation on each plane at vertex one
(the endpoint $v=1/2$). All new coordinates have the weight of
their group. On a lossless trajectory $E_g$ and $Z_g$ vanish, so
their equations impose exactly the old output conditions. The same
energy test and the same two criteria apply.

For the Lie calculation only, pass to orthonormal coordinates at
fixed $s$ by multiplying each group by the square root of its weight.
All internal entries are unchanged. Put $U=\bigoplus_g(U_g\oplus E_g)$,
$Z=\bigoplus_g Z_g$. The difference of the two full generators is
\[
 \mathcal D=G_1-G_0=H(s)\oplus D_Z
\]
on $U\oplus Z$, with $H(s)$ skew-symmetric. Choose a common integer
$B\ge1$ bounding $\norm{H(s)}_2$ over the cube. This is effective by
the entry bounds and weights in $[1/2,1]$. Number all planes across
all groups by distinct positive integers $j$ and set the $j$th
block of $D_Z$ equal to $\omega_j J$ with $\omega_j=10Bj$.
The basis change is used only in the proof.

\step{Step 2. Separation by commutators}
Work in the complexification of the generated Lie algebra.
For columns $a,b$ use $a\wedge b=ab\tp-ba\tp$ in this proof.
With $f_j,g_j$ the ordered unit columns of plane $j$, put
$u_j^\pm=f_j\mp\ii g_j$ and $x_j^\pm=e_g\tp\pm\ii r_j\tp$
in its group. The contribution of that plane to the skew coupling
in $G_0$ is
\begin{equation}\label{eq:lie}
 \tfrac12\big(u_j^+\wedge x_j^+ + u_j^-\wedge x_j^-\big).
\end{equation}
Since $\mathcal D$ is skew-symmetric,
\[
 [\mathcal D,a\wedge b]=(\mathcal D a)\wedge b+
                   a\wedge(\mathcal D b).
\]
The operator $\ad_{\mathcal D}=[\mathcal D,\,\cdot\,]$ is
diagonalizable over $\C$, by diagonalizing $\mathcal D$.
Measure its imaginary eigenvalues in units of $\ii$. The two
terms in \eqref{eq:lie} lie in the spectral bands
$\pm\omega_j+[-B,B]$, because $u_j^\pm$ have eigenvalues
$\pm\ii\omega_j$ and $x_j^\pm$ belong to $U_\C$.
The $U,U$ block of $G_0$ has frequencies in $[-2B,2B]$ and
the $Z,Z$ block is scalar. The indicated bands are pairwise
disjoint and miss $[-2B,2B]$. Interpolate a polynomial on the
finite spectrum equal to one in the chosen band and zero off it.
Applying this polynomial in $\ad_{\mathcal D}$ to $G_0$ shows that
each term of \eqref{eq:lie} belongs separately to the Lie algebra.

\step{Step 3. Matrix units inside one group}
Take two distinct planes $j,l$ in the same group. For any signs,
$\Re((x_j^\pm)\tp x_l^\pm)\ge1-\norm{r_j}_2\norm{r_l}_2\ge3/4$,
with the signs chosen independently. The two $u$ columns are
orthogonal to one another and to $U$ for the bilinear transpose.
Thus the bracket of the separated terms is a nonzero scalar times
$u_j^\pm\wedge u_l^\pm$. Taking linear combinations gives every
elementary skew between distinct planes. Bracketing two with a
common coordinate in another plane gives the internal skew on each
plane. We obtain the entire skew algebra on each $Z_g$ separately.

Summing \eqref{eq:lie} within this group gives its original
coupling, with row array say $R_g$. Commutation with skews on $Z_g$
replaces this array by their left products with $R_g$, with the
negative transpose in the other block. Products of elementary skews
span all matrices on $Z_g$. In matrix units,
$(E_{ij}-E_{ji})(E_{jl}-E_{lj})=E_{il}$ for distinct indices,
and further products give diagonal units. Thus every row of
$\op{row}(C_g)\oplus E_g^*$ is available in any single plane
coordinate. In particular we have all skews between $Z_g$ and
$E_g$, hence on $Y'_g=Z_g\oplus E_g$, and the skews coupling
each row of $C_g$ to each coordinate of $Y'_g$.

Subtracting the original couplings from $G_0$ gives the direct sum
of $K_{0g}\oplus(-\Id_{Y'_g})$ over the groups. Denote this matrix
by $T_0$. On a block from $Y'_g$ to $U_g$ the commutator with $T_0$
acts by $M\mapsto K_{0g}M+M$, and on the reverse block by
$N\mapsto-N-NK_{0g}$. The spectra have real parts $1$ and $-1$.
Polynomial interpolation therefore separates the two directions of
each coupling. Further commutators and linear combinations supply
the rows $C_g K_{0g}^j$ and their transposes, since $K_{0g}$ is
skew. By \eqref{eq:obs} this gives every matrix unit in both mixed
blocks. Their brackets yield all off-diagonal units and all diagonal
differences in the group, independently of the other groups.

\step{Step 4. Connecting the groups}
For one group only the trace direction remains. For several groups
the internal blocks of $\mathcal D$ are traceless, so we may first
subtract all of them. What remains consists of one link between
$z_X$ and $(R_i)_1$ for each $i$, with both directions nonzero.
Use a traceless diagonal supported in $Y_i$, with value $1$ at
$(R_i)_1$ and $-1$ at another coordinate there. The first and
second commutators with it isolate the difference and sum of the two
directed terms of that link, respectively. The local units now give
every directed unit across the link, and brackets through $X$ give
the units between different $Y_i$. Brackets of opposite units
give the remaining traceless diagonals.

In both cases $G_0$ has nonzero trace from damping. Thus the
complexified Lie algebra is the full matrix algebra. Equality of
dimensions proves the real assertion. The construction adds no
parameter dependence to either generator.
\end{proof}

%% file: sections/metzler.tex
\section{A strictly Metzler pair}\label{sec:metzler}
We return to the one-column construction before the additions of
Section~\ref{sec:lie}. We will realize its transitions as quotients
of positive transitions. A constant coordinate in the undamped
equations supplies a scalar summand in a limiting system, and
the complement of that summand is uniformly exponentially stable.

\subsection{A polytope for the stable complement}
The following lemma preserves the number of generators. Its
two-sided estimate applies separately to every measurable choice
of convex coefficients.

\begin{lemma}\label{lem:positive}
Let $H_i(\xi,s)$ be real matrices with rational polynomial entries
on $I\times I^p$, where $i$ ranges over a finite list. Assume
\begin{equation}\label{eq:limit}
 H_i(0,s)=0\oplus D_i
\end{equation}
with a scalar zero summand and a fixed UES list $(D_i)$ of positive
order. One can effectively choose a rational $0<\xi\le1$, rational
matrices $P,R$ with $PR=\Id$, and strictly Metzler $G_i(s)$ such
that $P G_i(s)=H_i(\xi,s)P$. For the transitions $U,V$ of $G,H$
under the same simplex coefficients,
\begin{equation}\label{eq:two}
 PU=VP,\qquad \norm U_1\le\norm V_1\norm P_1,\qquad
 \norm V_1\le\norm P_1\norm R_1\norm U_1 .
\end{equation}
Parameter changes of $G_i$ equal the corresponding changes of $H_i$
multiplied by $R$ on the left and $P$ on the right.
\end{lemma}

\begin{proof}
We first obtain a rational polytope on which the $D_i$ point strictly
inward. Take $a>0$ strictly below a common decay rate and let
$N(x)=\sup_{t,\sigma}\ee^{at}\norm{\Phi^D_\sigma(t)x}_2$.
This is a norm and $N(\ee^{tD_i}x)\le\ee^{-at}N(x)$ by
concatenation. For any dual unit row $q$ supporting the unit ball
at $x$, so $N(x)=qx=1$, we have $qD_i x\le-a$ by taking the
right derivative of $q\ee^{tD_i}x\le\ee^{-at}$ at zero.

Take centrally symmetric full-dimensional rational polytopes tending
in Hausdorff distance to this ball, by finite nets and rational
approximations of their points and negatives. Eventually at every
vertex $v_j$ of such a polytope every nonzero supporting row $q$
satisfies $qD_i v_j<0$. Otherwise choose a subsequence with the
same $i$, with the vertices converging and the supporting rows
normalized to dual norm one also converging. In the limit the rows
still support at the limiting point by Hausdorff convergence,
contradicting the bound $-a$.

Write $v_1,\ldots,v_l$ for the vertices of one such polytope.
For every $i,j$ there are strictly positive rational coefficients
satisfying
\begin{equation}\label{eq:poly}
 D_i v_j=\sum_{u\ne j} a_{iju}(v_u-v_j).
\end{equation}
Indeed the cone of the differences has interior by full dimension.
It is closed, since each element is a nonnegative combination of
an independent subset by elimination of dependences, and there are
finitely many subsets. A nonzero row nonpositive on this cone
supports the polytope at $v_j$. By separation and the strict
inequality, $D_i v_j$ lies in the interior of the cone. Subtracting
a sufficiently small positive multiple of the sum of the differences
preserves membership. This gives positive real coefficients in
\eqref{eq:poly}, and a rational solution follows by rational
elimination of the linear equations and approximation in the free
variables. Thus enumeration of finite rational point sets and
positive rational coefficients satisfying \eqref{eq:poly} with
full affine span terminates. Computing the norm $N$ is unnecessary.

Use $p_j=(1,v_j\tp)\tp$ as columns of $P$ and take any rational
right inverse $R$, possible by the affine span. In column $j$ of
$G_i^0$ put $a_{iju}$ at row $u\ne j$ and choose the diagonal
to give column sum zero. Equation \eqref{eq:poly} gives
$P G_i^0=(0\oplus D_i)P$. Set
\begin{equation}\label{eq:lift}
 G_i(s)=G_i^0+R\big(H_i(\xi,s)-H_i(0,s)\big)P .
\end{equation}
All off-diagonal entries remain positive for a common sufficiently
small rational $\xi>0$. One can find it by bounding the perturbation
by $\xi$ times sums of absolute polynomial coefficients. The identity
$PR=\Id$ now gives the required intertwining and parameter dependence.

By uniqueness of linear evolution, $PU=VP$ for all the stated laws.
Every $U$ is entrywise nonnegative, since a scalar shift makes all
the generators entrywise nonnegative and the ordered integral series
then has nonnegative terms. The first row of $P$ is all ones, so
the column sums of $U$ are the first coordinates of $Vp_j$. Their
maximum is $\norm U_1$. This proves the first norm estimate in
\eqref{eq:two}, and $V=PUR$ proves the other.
\end{proof}

\subsection{The limiting system and the decision reduction}
To apply the lemma, retain the parameter $\xi$ of \eqref{eq:couple}
and \eqref{eq:outputcouple}. Multiply the column of the entire
output array at the distinguished coordinate $\alpha$ of $T_X$ by
$\xi$, and retain the negative transpose in the generator. Call the
resulting vertices $H_0(\xi,s),H_1(\xi,s)$. For $\xi>0$ this changes
the zero-output problem only by replacing $T_X$ by the tensor with
its distinguished coordinate multiplied by $\xi$. Indeed this
invertible scaling commutes with $K(v)$ by Theorem~\ref{thm:scalar}(1)
and the extra dynamics \eqref{eq:couple} do not use $T_X$ directly.
The energy identity still holds, since all output couplings stay
within groups.

At $\xi=0$ that coordinate splits off as the scalar zero summand
in \eqref{eq:limit}.
The complement is independent of $s$, since all $\kappa_i=1$.
To show it is UES suppose it had a nonzero lossless trajectory.
The $X$ tensor has zero distinguished component, hence is zero by
Theorem~\ref{thm:scalar}. Thus $P_X=z_X=0$. If any other tensor
is nonzero, the comparison in \eqref{eq:scale}--\eqref{eq:match}
still applies with $\alpha=0$ and $\xi=0$. The first identity
of \eqref{eq:match} gives $\beta_i=0$ for every $i$, and then
$\gamma_i=0$ from \eqref{eq:scale}. This is impossible. With all
tensors zero all coordinates vanish by \eqref{eq:outputcouple}.
Lemma~\ref{lem:contact} proves UES of the complement.

Lemma~\ref{lem:positive} now applies. The coefficients of the two
vertices in $s$ remain rational affine, and $G_0$ is constant.
The rank of $G_1(s)-G_1(s')$ is at most one by \eqref{eq:lift}.
By \eqref{eq:two} the two systems have the same exponent and the
same boundedness and periodic decay properties. A trajectory of $H$ bounded away
from zero with initial vector $x$ lifts to one of $G$ starting
at $Rx$, since $P U R x=Vx$. Constant matrices in the hull are
Hurwitz, uniformly by compactness. These conclusions concern
ordinary strictly Metzler matrices in their physical coordinates.
Their rank-one parameter changes can involve many entries.

\begin{proof}[Proof of Theorems~\ref{thm:decision} and~\ref{thm:regions}]
The upper bounds and necessity were proved in
Section~\ref{sec:growth}. For each $p$ the program enumerating
$I^p\setminus K_*$ in Section~\ref{sec:relation} is fixed.
Apply Proposition~\ref{prop:graph} to its index and include
\eqref{eq:nocycle}. Use the polynomial relation
\eqref{eq:F} so obtained.

\step{Theorem~\ref{thm:decision}}
For $p=1$ use \eqref{eq:couple} with $\xi=1$ and
Proposition~\ref{prop:lie}. By Proposition~\ref{prop:dynamics}
there is UES exactly off $K_*$, and there is no periodic hull
obstruction at any parameter. On $K_*$ the exponent is zero and
Lemma~\ref{lem:contact} supplies the listed trajectory. The diagonal
metric has weights between $1/2$ and one, so the bounds hold also
in Euclidean norm up to a fixed factor. Equation \eqref{eq:dyad}
gives c.e.-hardness of strict negativity and co-c.e.-hardness of
both equality and nonnegativity. All entries except the specified
one are fixed. In particular the order does not encode the program.

\step{Theorem~\ref{thm:regions} (1)}
Use the same construction with $p$ groups $Y_i$. Its only
changing entries are $-(1+s_i)/2$ before reparametrization.
Given the index $e$ of a program enumerating $I^p\setminus K$,
we have $K=K_e$. We compute $F_e$ from $e$ alone and substitute
$F_e(s)$ for $s$ throughout the pair. By \eqref{eq:slab} this gives
\eqref{eq:target} for $K_e$ with the same order, the same number
of varying entries and the asserted metric and Lie properties.

\parthead{2}
Use \eqref{eq:ranktwo} with Proposition~\ref{prop:lie}, followed
by the same substitution. The common Euclidean dissipation and
rank bound persist, as do the dynamical conclusions by
Proposition~\ref{prop:dynamics}.

\parthead{3}
Use the strictly Metzler lift just proved for $K_*$, then apply
the same substitution. The constants in \eqref{eq:two} are
independent of $s$, so boundedness is uniform. In all three cases
the absence of cycles gives exponential decay for every periodic
hull law, and UES holds on the complement of the prescribed
effectively closed set. All fixed matrices and substitutions are
produced by terminating rational procedures.
\end{proof}

%% file: sections/conclusions.tex
\section{Consequences and limits of the decision theorem}\label{sec:end}
The distinction between strict and non-strict estimates has
consequences for both certificates and parameter dependence. We first
consider what a stopping rule for a search could depend on.

\subsection{No computable bound on the search}\label{sec:cert}
For a list $\cA$ call a real homogeneous polynomial $V$ of positive
degree a strict certificate if at every $x\ne0$ it satisfies
\begin{equation}\label{eq:strict}
 V(x)>0,\qquad \nabla V(x)A_i x<0 \quad(1\le i\le m).
\end{equation}
Mason, Boscain and Chitour \cite[Theorems~1--2]{MBC} established
existence of common polynomial Lyapunov functions for uniformly
exponentially stable systems and unboundedness of the required
degree over stable planar pairs. For discrete products, Ahmadi and
Jungers \cite[Corollary~4]{AJ} state that no total computable function
of the rational matrices bounds the polynomial Lyapunov degree on
strictly stable instances. Corollary~\ref{cor:cutoff} gives the
continuous-time obstruction even on a fixed line, with the binary
input length as the argument of the proposed bound.

\begin{corollary}\label{cor:cutoff}
On stable instances of the line of Theorem~\ref{thm:decision},
as a function of the binary input length there is no computable
upper bound for either the least positive integer $N$ with $M(N)<1$
in the indicated quadratic norm or the least degree in
\eqref{eq:strict}. Nor is there a positive computable lower bound
for $-\lambda$ on these instances as a function of that length.
\end{corollary}

\begin{proof}
A gap bound would decide UES by computation of the exponent,
since the only other value on the line is zero. For the horizon
assertion suppose a positive integer bound $B$ were available.
An edge path of length $B$ gives a lossless segment of length
$B\pi$ by \eqref{eq:real} and the construction of Section~\ref{sec:pairs}.
All linear outputs hold also on this finite interval, including after
Section~\ref{sec:lie}. Thus $M(B)=1$ by Lemma~\ref{lem:closure}
and monotonicity. The existence of a path of length $B$ at a
rational parameter is decidable by the finite union of rational
polyhedra in Proposition~\ref{prop:graph}. One can enumerate the
branch sequences and eliminate variables in linear inequalities
by comparing each lower bound with each upper bound. The extra
rotation and witnesses preserve existence of finite paths. Every
unstable instance in the sense of failure of UES has paths of
every length. The bound would therefore decide UES without testing
a transcendental equality at a given time.

For the degree assertion we give both the existence and the fixed
degree decision argument. By homogeneity and compactness of the
sphere, \eqref{eq:strict} gives $\dot V\le-cV$ for some common
$c>0$ along every listed law and bounds $V$ above and below by
positive multiples of a power of the norm. Hence UES follows.
Conversely let $N_*$ be a norm contracting at some rate $a>0$
as in Lemma~\ref{lem:positive}, and $K$ its dual unit ball, written
in column coordinates. Then
$\ee^{t A_i\tp}K\subset \ee^{-at}K$. In state dimension $n$ take
\[
 V(x)=\int_K (z\tp x)^{2l}\,dz .
\]
This homogeneous polynomial is positive off zero since $K$ has
interior. Changing variables gives
\[
 V(\ee^{t A_i}x)
 =\ee^{-t\tr A_i}\int_{\ee^{t A_i\tp}K}(z\tp x)^{2l}\,dz
 \le\ee^{-t(\tr A_i+(2l+n)a)}V(x).
\]
For large enough $l$ all exponents in parentheses are positive.
The right derivative at zero proves \eqref{eq:strict}.

At any fixed degree, existence of the coefficients in
\eqref{eq:strict} is a quantified polynomial condition over the
reals. We recall a short decision argument to make explicit the
termination used here. To eliminate one existential variable $y$,
it suffices to determine the sign patterns of a finite list of
polynomials in $y$ with coefficients depending on the other variables.
Branch on degrees, discarding identically zero polynomials with
their signs recorded. For the product $P$ of the remaining
polynomials it suffices to test at real roots of $P$, at real roots
of $P'$ if nonconstant, and at both infinities using eventual signs.
Each bounded interval between consecutive distinct roots of $P$
contains a root of $P'$ by Rolle's theorem. Constant products need
only the eventual signs.

For clarity, at the roots of either nonconstant polynomial take
its monic square-free part $g$ by Euclidean division. For a product
$Q$ of the tested polynomials with exponents in $\{0,1,2\}$, the
signature of the form
\[
 (u,v)\longmapsto\tr(\text{multiplication by }Quv
                                  \text{ on }\R[y]/(g))
\]
equals $\sum_{g(r)=0,\ r\in\R}\op{sign}Q(r)$, the square-free
case of Hermite's formula \cite[Theorem~5.1.3]{LPR}. Indeed the
algebra splits by interpolation into real fields and one complex
field per conjugate pair. Each real summand contributes its sign.
On a complex summand the real form $2\Re(Q(r)uv)$ is zero or has
one eigenvalue of each sign. These signatures determine the counts
of all sign patterns, since $1,x,x^2$ span functions on
$\{-1,0,1\}$ and products span functions on its finite powers.
Euclidean divisions and diagonalization of a real symmetric form
use only arithmetic and tests of signs, with finitely many branches
on vanishing pivots. If only off-diagonal entries are nonzero,
a sum of two basis vectors gives a nonzero diagonal pivot. Clearing
denominators on each branch gives polynomial sign tests in the
remaining variables. Iteration and negation decide the sentence.

A computable bound on the required degree would therefore give a
finite decision procedure by trying every degree up to the bound.
This contradicts Theorem~\ref{thm:decision}.
\end{proof}

\subsection{What the parameter can conceal}
Even one real parameter can separate numerical approximation from
deciding where stability ends. Let $H\subset\N$ be a c.e.\
undecidable set and put
\[
 \alpha=\tfrac14+\sum_{e\in H}4^{-e-2}.
\]
The partial sums from an enumeration without repetitions increase
to $\alpha$, so $[\alpha,1]$ is effectively closed. The total tail
after position $e$ is at most one third of the term at $e$.
A computable $\alpha$ would thus decide the successive membership
bits by subtraction and approximation. Applying
Theorem~\ref{thm:regions} gives a rational affine line stable
exactly for $s<\alpha$, with noncomputable threshold $\alpha$.

On another rational affine line, UES holds at every computable
parameter, while the zero set has measure at least $7/8$. List all
programs for rational approximations and run program $i$ on a
request for precision $2^{-i-6}$. If it returns a rational, delete
the open interval of radius $2^{-i-5}$ around that number. The
total deleted length is at most $1/8$. Every computable point
has a program giving the prescribed accuracy, and hence is deleted.
The remainder in $I$ is effectively closed. Apply
Theorem~\ref{thm:regions} to it. Even on just the rational parameters
there can be no uniform exponential estimate. For each fixed time
and law such an estimate would pass to all real parameters by
continuity of the integral equation.

\subsection{Scope of the constructions}
The rank-one change of the strictly Metzler pair can have mixed
signs in many entries. When a single entry of a Metzler generator
increases and everything else is fixed, transitions increase
entrywise for each listed law. Indeed after a common scalar shift
the ordered integral series has nonnegative factors ordered
entrywise. Thus the UES region is downward closed in that entry.
Arbitrary regions require the distinction between rank and the
number of varying entries.

The absence of any dwell constraint in \eqref{eq:model} is also
essential for the examples. For either signed pair, at a fixed
parameter and any $\delta>0$, the maximum of the two constant
flow norms at time $\delta$ in the given metric is some $q<1$.
A complete hold of length $t\ge\delta$ contributes at most
$q^{\lfloor t/\delta\rfloor}\le q^{t/(2\delta)}$. The unfinished
hold costs at most a fixed prefactor, by separating off an interval
of length less than $\delta$. Thus imposing minimum dwell time
$\delta$ gives uniform decay even at the zero instances of the
unrestricted problem.

The proof gives fixed finite orders by effective constructions.
The polynomial degree search and the full tensor power can be very
large. The least possible order for the decision obstruction is
left open. Computability of the exponent and decidability of its
sign under a nonzero promise hold independently of those orders.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

%% file: main.bbl
\begin{thebibliography}{99}

\bibitem{AJ}
A.~A. Ahmadi and R.~M. Jungers,
\emph{Lower bounds on complexity of Lyapunov functions for switched
linear systems},
\href{https://arxiv.org/abs/1504.03761v1}{arXiv:1504.03761v1}, 2015.

\bibitem{BJN}
M. Balde, P. Jouan and S. Naciri,
\emph{Stability of uniformly bounded switched systems and observability},
\href{https://arxiv.org/abs/1201.4078v2}{arXiv:1201.4078v2}, 2015.

\bibitem{BT}
V. D. Blondel and J. N. Tsitsiklis,
\emph{The boundedness of all products of a pair of matrices is undecidable},
\href{https://doi.org/10.1016/S0167-6911(00)00049-9}{Systems Control Lett.\
\textbf{41} (2000), 135--140}.

\bibitem{BM}
J. Bochi and I. D. Morris,
\emph{A Poincar\'e--Bendixson theorem for Bebutov shifts and
applications to switched systems},
\href{https://arxiv.org/abs/2601.05863v1}{arXiv:2601.05863v1}, 2026.

\bibitem{Breuillard}
E. Breuillard,
\emph{On the joint spectral radius},
in \emph{Analysis at Large}, Springer, 2022, 1--16.
Numbering in \href{https://arxiv.org/abs/2103.09089v2}{arXiv:2103.09089v2}.

\bibitem{Chen}
R. Chen, \emph{Undecidability of strict stability for nonnegative
rational matrices}, preprint,
\href{https://doi.org/10.5281/zenodo.25124789}{Zenodo 25124789},
12 December 2026.

\bibitem{CDHMS}
Y. Chitour, J. Daafouz, I. Haidar, P. Mason and M. Sigalotti,
\emph{A Berger--Wang formula for impulsive switched systems},
\href{https://arxiv.org/abs/2507.02434v3}{arXiv:2507.02434v3}, 2026.

\bibitem{CGM}
Y. Chitour, M. Gaye and P. Mason,
\emph{Geometric and asymptotic properties associated with linear
switched systems},
\href{https://arxiv.org/abs/1409.4524}{arXiv:1409.4524}, 2014.

\bibitem{FV}
E. Fornasini and M. E. Valcher,
\emph{On the stability of continuous-time positive switched systems
with rank one difference},
\href{https://www.dei.unipd.it/~meme/MEV/Publications_files/StabPosSwitchRank1_Kaczorek.pdf}{Control
Cybernet.\ \textbf{42} (2013), 47--62}.

\bibitem{GO}
L. Gurvits and A. Olshevsky,
\emph{On the NP-hardness of checking matrix polytope stability and
con\-tin\-u\-ous-time switching stability},
\href{https://doi.org/10.1109/TAC.2008.2007177}{IEEE Trans.\ Automat.\
Control \textbf{54} (2009), 337--341}.
Numbering in \href{https://arxiv.org/abs/math/0611092v4}{arXiv:math/0611092v4}.

\bibitem{Hooper}
P. K. Hooper,
\emph{The undecidability of the Turing machine immortality problem},
\href{https://doi.org/10.2307/2269811}{J. Symbolic Logic \textbf{31}
(1966), 219--234}.

\bibitem{Kari}
J. Kari, \emph{On the undecidability of the tiling problem},
in \href{https://doi.org/10.1007/978-3-540-77566-9_7}{\emph{SOFSEM 2008}, Lecture Notes in Computer Science
\textbf{4910}, Springer, 2008, 74--82}.

\bibitem{KO}
J. Kari and N. Ollinger,
\emph{Periodicity and immortality in reversible computing},
\href{https://www.univ-orleans.fr/lifo/Members/Nicolas.Ollinger/talks/2008/08/ippp.pdf}{MFCS 2008 presentation slides}, 2008.

\bibitem{Li}
Z. Li, \emph{Strict stability of two nonnegative rational matrices in
fixed dimension}, preprint,
\href{https://doi.org/10.5281/zenodo.25365620}{Zenodo 25365620},
18 December 2026.

\bibitem{Liu}
J. Liu, \emph{Undecidability of strict stability for two positive
rational matrices},
\href{https://hexagonmath.org/2612.06421v1}{Hexagon 2612.06421v1},
23 December 2026.

\bibitem{LPR}
H. Lombardi, D. Perrucci and M.-F. Roy,
\emph{An elementary recursive bound for effective Positivstellensatz
and Hilbert 17-th problem},
\href{https://arxiv.org/abs/1404.2338v3}{arXiv:1404.2338v3}, 2017.

\bibitem{LuO}
H. Lu, \emph{The exact complexity of stabilizing continuous-time
linear systems by open-loop switching},
\href{https://github.com/h-lu/continuous-switching-stabilizability-complexity-public/tree/3bc287136bad4e1da6fd7a939ba40929f709a61e}{public manuscript and source, revision 3bc2871}, 2026.

\bibitem{LuI}
H. Lu, \emph{Singular limits of maximal Lyapunov exponents under
arbitrary impulsive switching},
\href{https://hexagonmath.org/2612.08233v1}{Hexagon 2612.08233v1},
26 December 2026.

\bibitem{MBC}
P. Mason, U. Boscain and Y. Chitour,
\emph{Common polynomial Lyapunov functions for linear switched systems},
\href{https://arxiv.org/abs/math/0403209v2}{arXiv:math/0403209v2}, 2004.

\bibitem{MP}
T. Mejstrik and V. Yu. Protasov,
\emph{Stability under dwell time constraints: Discretization revisited},
\href{https://arxiv.org/abs/2402.04795v1}{arXiv:2402.04795v1}, 2024.

\bibitem{Morris}
I. D. Morris,
\emph{Stability with respect to periodic switching laws does not imply
global stability under arbitrary switching},
\href{https://arxiv.org/abs/2510.08074v1}{arXiv:2510.08074v1}, 2025.

\bibitem{PJ}
V. Yu. Protasov and R. M. Jungers,
\emph{Stability of linear switching systems and Markov--Bernstein
inequalities for exponents},
\href{https://arxiv.org/abs/1407.3927v1}{arXiv:1407.3927v1}, 2014.

\bibitem{SLL}
I.~O. Shevchenko, J. Liu and X. Liu,
\emph{Uniform stability of continuous-time switched linear systems
is undecidable}, preprint,
\href{https://arxiv.org/abs/2612.44214v1}{arXiv:2612.44214v1},
28 December 2026.

\bibitem{Hex}
\emph{Undecidability of strict stability for finite families of
rational matrices},
\href{https://hexagonmath.org/2612.03376v1}{Hexagon 2612.03376v1},
17 December 2026. The title page identifies Toru Tanaka as human
sponsor and submitter and disclaims human authorship of the proof,
formalization and exposition.

\end{thebibliography}
